\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal]{hyperref}
\usepackage{xcolor}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{165364}
\hypersetup{pdftitle={Diagonal systems of odd powers},colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\mM}{\mathfrak M}
\newcommand{\mm}{\mathfrak m}
\newcommand{\e}{\varepsilon}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\den}{\operatorname{den}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\ex}{\mathrm e}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Ocal}{\mathcal O}

\newcommand{\ba}{\boldsymbol a}
\newcommand{\bu}{\boldsymbol u}
\newcommand{\bal}{\boldsymbol\alpha}
\newcommand{\bbe}{\boldsymbol\beta}
\newcommand{\bx}{\boldsymbol x}
\newcommand{\by}{\boldsymbol y}

\newcommand{\codim}{\operatorname{codim}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\cS}{\mathfrak S}
\newcommand{\cJ}{\mathfrak J}
\newcommand{\Pp}{\mathbb P}

\newcommand{\threshold}{\sigma}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\title{\bfseries Artin's conjecture for systems of diagonal forms\\ of a common odd degree}
\author{Khai-Hoan Nguyen-Dang}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We prove that $r$ diagonal forms of the same odd degree $k\ge3$ in at least $rk^2$ variables have a common nontrivial zero over every number field and every nonarchimedean local field.
\end{abstract}

\section{Introduction}
Every homogeneous polynomial of positive degree vanishes at the
origin. How many variables guarantee a second zero? For a single
equation over $\Q_p$, Artin proposed the following answer in 1936
\cite[part~(b), pp.~2--3]{TerHistory}.

\smallskip
\noindent\textbf{Artin's original conjecture (one form).}
\emph{Let $p$ be a prime and let $F\in\Q_p[x_1,\ldots,x_n]$ be
homogeneous of degree $d\ge1$. If $n>d^2$, then $F(\bx)=0$ for
some $\bx\in\Q_p^n\setminus\{0\}$.}
\smallskip

A field $E$ is called $C_2$ if this assertion holds in every degree
with $E$ in place of $\Q_p$. Artin expected this property to hold
both for totally imaginary number fields \cite[p.~x]{LangTate}
and for all nonarchimedean local fields \cite[p.~477]{Tate}.
By a nonarchimedean local field we mean a complete discretely
valued field with finite residue field.

In 1966 Terjanian \cite{Ter} constructed a quartic form over $\Q_2$
in $18>4^2$ variables whose only zero is the origin. His form
contains mixed terms such as $x_1^2x_2x_3$, so the example leaves
open the question for diagonal forms, in which only pure powers
occur.

The bound for simultaneous equations comes from a theorem of Lang
\cite{Lang} and Nagata \cite[p.~237, Theorem~1a]{Nagata}.
Over a $C_2$ field, any $r$ forms of the same degree $k$ in
$n>rk^2$ variables have a common nontrivial zero. The later
conjecture for diagonal forms asks whether this bound still holds
over fields such as $\Q_2$.

Let $A=(\ba_1,\ldots,\ba_n)$ be an $r$ by $n$ matrix over a field
$E$, with $r\ge1$. We write the $r$ diagonal equations of common
degree $k\ge1$ as a single vector equation
\begin{equation}\label{sys}
 \ba_1x_1^k+\cdots+\ba_nx_n^k=0.
\end{equation}

\noindent\textbf{Conjecture for simultaneous diagonal equations.}
\emph{Suppose that $A$ has integer entries and that $n>rk^2$.}
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Local formulation} (Br\"udern and Godinho
\cite[p.~305, (1)--(2)]{BG}).
For every prime $p$, system~\eqref{sys} has a solution in
$\Q_p^n$ other than the origin.
\item \emph{Integral formulation} (Cook \cite[p.~191, (1)--(2)]{Cook}).
If system~\eqref{sys} has a nontrivial real solution, then it has
a nontrivial solution in $\Z^n$.
\end{itemize}

For even $k$, the integral formulation fails. For any $n>2k^2$ the equations
\[
 x_1^k=2x_2^k,\qquad x_3^k+\cdots+x_n^k=(n-2)x_2^k
\]
have the nonsingular real zero $(2^{1/k},1,\ldots,1)$. At a rational
zero, $x_2\ne0$ would give $k v_2(x_1/x_2)=1$. Thus $x_1=x_2=0$,
and positivity forces all other coordinates to vanish.

Br\"udern and Wooley \cite[(1.2) and \S7]{BWQ} give a stronger
example. For every $n\ge9$ they exhibit a pair of diagonal quartics
with nonsingular zeros over every completion of $\Q$ but no
nontrivial rational zero.

For odd $k$ the real condition is automatic. Since $n>r$, there
is a nonzero real vector $\by$ with $A\by=0$. Taking the real
$k$th root of each coordinate gives a solution of~\eqref{sys}.

Call the system \emph{anisotropic} if its only zero in $E^n$ is the
origin. Let $D_E(k,r)$ be the supremum of $n$ over anisotropic
systems \eqref{sys}. Thus $D_E(k,r)+1$, when finite, is the least
number of variables that always suffices.

\begin{mainthm}\label{A}
Let $E$ be a number field or a nonarchimedean local field.
For every odd integer $k\ge3$,
\[
                        D_E(k,r)<rk^2.
\]
In particular, $r$ integral diagonal forms of degree $k$ in
$n\ge rk^2$ variables have a common nontrivial integral zero.
\end{mainthm}

Theorem~\ref{A} proves both formulations for every odd $k\ge3$
and also covers the boundary case $n=rk^2$.
For $k=1$ the strict inequality is necessary, since $D_E(1,r)=r$.
Over $\Q$ one clears denominators to pass to integral zeros.

For even $k$, the local conjecture asks whether
$D_{\Q_p}(k,r)\le rk^2$ for every prime $p$ and every $r$.
One passes from integral to $p$-adic coefficients by scaling,
approximation and compactness of the $p$-adic unit sphere.
Davenport and Lewis \cite[Theorem~1]{DL1} proved the bound for
$r=1$, and Kaesberg \cite[\S1]{Kae} completed the case $r=2$
for odd $p$. We will treat the even-degree local Artin conjecture
in a forthcoming project.

\subsection{Large degrees}
All logarithms without subscripts are natural.
\begin{mainthm}\label{B}
For arbitrary positive integers $r=r(k)$,
\[
 \limsup_{\substack{k\to\infty\\ k\ {\rm odd}}}
 \frac{D_{\Q}(k,r)}{rk\log_2 k}
 =
 \limsup_{\substack{k\to\infty\\ k\ {\rm odd}}}
 \frac{\sup_p D_{\Q_p}(k,r)}{rk\log_2 k}=1.
\]
The upper bounds are uniform in $r$. Both equalities remain true
if $k$ is restricted to square-free odd integers.
\end{mainthm}

Chowla and Shimura's example \cite{CS} already gives the lower
bound. For one equation the sharp local limit superior is due to
Tiet\"av\"ainen \cite{Tiet}. The upper bound here is linear in the number of equations,
even when $r$ grows with $k$.

Section~\ref{sec:uniform} proves the uniform estimate
$(1/6+o(1))rk^2$ when the field is allowed to vary. For a fixed
number field we obtain $(4k\log k+O(k))r$ by diminishing ranges.
This last bound is uniform over all fields under consideration
if $k$ is cube-free.
Section~\ref{sec:sharp} constructs matching local and global
obstructions of size $(1+o(1))rk\log_2 k$ along a sequence of
degrees for every fixed number field. The last corollary uses
a marked moment estimate from \cite{DW} to obtain the corresponding
global upper bound. This is the only result requiring that estimate.

\subsection{Different powers and approximation}
Let $k_1,\ldots,k_n$ be odd integers at least three. We consider
\begin{equation}\label{weighted}
 \boldsymbol F(\bx)=\sum_{j=1}^n\ba_jx_j^{k_j}=0.
\end{equation}
The dilation $x_j\mapsto u^{M/k_j}x_j$, with
$M=\operatorname{lcm}_j k_j$, multiplies $\boldsymbol F$ by $u^M$.
Thus the passage to integral zeros still works. Here a degree is
attached to a \emph{column}. Attaching degrees instead to the
\emph{rows} leads to the different problem for which Wooley
\cite{W} disproved the general sum-of-squares prediction.

Define, for $k\ge3$,
\begin{equation}\label{sigma}
 \threshold(k)= k(k+1)-
       \max_{1\le h\le k-1}\frac{h(2k+1-h)}{h+1},
\end{equation}
where $h$ runs over the integers. For example,
$\threshold(3)=26/3$, $\threshold(5)=24$ and $\threshold(7)=47$.
Taking $h=2$ gives $\threshold(k)\le k^2-(k-2)/3$.
Equivalently, $\threshold(k)=k^2-k-3+
\min_{2\le j\le k}(j+(2k+2)/j)$, so $\threshold(k)>k(k-1)$.

\begin{mainthm}\label{C}
Let $E$ be as in Theorem~\ref{A}. Then $\boldsymbol F$ has a
nontrivial zero over $E$ whenever
\[
                 \sum_{j=1}^n\frac1{\threshold(k_j)}>r .
\]
In particular, $\sum_j k_j^{-2}\ge r$ suffices.
\end{mainthm}

How far below $rk^2$ can we go? For a common odd degree $k$,
Theorem~\ref{C} requires only $n>r\threshold(k)$. The last row
gives the least integer satisfying this inequality.
\[
\begin{array}{l@{\qquad}*{6}{c}}
 (k,r) & (3,4)&(5,2)&(5,3)&(7,1)&(7,2)&(9,2)\\
 rk^2  & 36 & 50 & 75 & 49 & 98 & 162\\
 \lfloor r\threshold(k)\rfloor+1 & 35 & 49 & 73 & 48 & 95 & 157
\end{array}
\]
For odd $k\ge7$, Theorem~\ref{alllocal} shows that $n>rk(k-1)$
already suffices over every nonarchimedean local field.

Over $\Q$ and every $\Q_p$ the weights in Theorem~\ref{C}
can be increased to $1/\min\{\threshold(k_j),s(k_j)\}$ with
$s(k)\le k^2$ and $s(k)\le (1+o(1))k\log_2 k$,
as specified in \eqref{ak}.

For approximation one must take account of the distribution of the
columns. The following hypothesis can be checked on the finitely
many subspaces spanned by subsets of columns.

\begin{mainthm}\label{weak}
Let $K$ be a number field. Suppose that for every proper linear
subspace $W\subset K^r$ one has
\begin{equation}\label{weakcondition}
 \sum_{\ba_j\notin W}\frac{1}{\threshold(k_j)}>\codim W.
\end{equation}
Given a finite set $S$ of places of $K$ and a zero of
$\boldsymbol F$ in each $K_v^n$ for $v\in S$, one can approximate
the prescribed zeros simultaneously to arbitrary precision by a
zero in $(K^\times)^n$.
\end{mainthm}

For the general theory over number fields, Skinner \cite{SkinnerWA}
deduced weak approximation for smooth complete intersections in
sufficiently many variables from a counting theorem. Here no
smoothness assumption is imposed on the prescribed zeros.
In particular the conclusion holds if the sum of the $k_j^{-2}$
outside each $W$ is at least $\codim W$. The counting formula
in Section~\ref{sec:integral} has a power saving for fixed smooth
weights and residue classes.

Some restriction on the columns is essential for approximation.
Over $\Q$ take $x_1^3-x_2^3=0$ as one equation and a sum of
arbitrarily many further cubes in disjoint variables as the other.
Every rational zero has $x_1=x_2$, whereas over $\Q_7$ the first
two coordinates can be distinct cube roots of unity. Thus arbitrarily
many nonzero columns and full row rank alone do not suffice.

\subsection{Earlier work}
Davenport and Lewis \cite{DL1,DL2} established the local bound
$k^2$ for a single additive form over $\Q_p$ and $2k^2$ for a pair
of common odd degree. For the integral problem see also Vaughan's
work on single equations and pairs of cubics \cite{Va,Vb}.
The general bound of Davenport and Lewis \cite{DL} for simultaneous
equations of odd degree is of order $r^2k\log(3rk)$. Cook
\cite[Theorems 1 and 2]{Cook} proved integral solubility for two
quintics in 51 variables and improved the general estimate for
large odd degrees and fixed $r$. See also Br\"udern and Godinho
\cite{BG,BG2} and Kaesberg \cite{Kae}. More refined results are
available in small degrees. For example, Parsell and Wooley
\cite{PW} obtain 34 variables for two quintics subject to
$11$-adic solubility. For cubics with every $r$ columns independent,
Br\"udern and Wooley \cite{BWC} prove the Hasse principle for $n>6r$.

Over finite extensions $E/\Q_p$, Brink, Godinho and Rodrigues
\cite{BGR} gave the bound $4[E:\Q_p]r^2k^2$. Skinner \cite{Skinner}
obtained $3r^2k^2$ for odd $p$ and $8r^2k^2$ for $p=2$, independently
of the extension. Both results allow either parity. For a single
form over an unramified extension with $p$ odd, see Leep and
Sordo Vieira \cite{LSV}. In equal characteristic the classical
$C_2$ theorem and the Lang--Nagata theorem \cite{Lang,Nagata}
already give solubility for $n>rk^2$, even for arbitrary forms of
common degree. The local argument below works in both
characteristics and gives the stronger weighted assertion.

Cook \cite[p.~207, (110)--(112)]{Cook} observed that improving the
circle method alone would not lower his bound. For fixed $r\ge2$
and sufficiently large odd $k$, his analytic argument for coefficients
in general position used $O(rk\log k)$ variables, whereas his
$p$-adic bound was of order $r^2k\log k$. We remove the extra
factor of $r$ by assigning each variable a weight derived from a
probability measure on powers with nonnegative Fourier transform.
A total weight greater than $r$ guarantees a nontrivial local zero.
The same weights control how often each column may occur among
the bases used in the circle method.
Both arguments then work for $n>r\threshold(k)$, which includes
$n=rk^2$ since $\threshold(k)<k^2$.

\subsection{Outline of the proof}
Pass locally to the variables $y_j=x_j^{k_j}$. For independent
random powers with nonnegative Fourier transforms, orthogonality
gives a lower bound $q^{-mr}$ for the probability of satisfying
$r$ integral linear congruences modulo $\pi^m$. Anisotropy would
force all $y_j$ into a ball of radius $O(q^{-m})$. The mass of this
ball determines the weight of each variable. Section~\ref{sec:measure}
contains the whole local argument for $\Q_p$. In general one has
to account for several terms in the binomial expansion at once.
Section~\ref{sec:wild} bounds the mean on each exceptional shell
by counting residue classes and sums the losses by telescoping.

An estimate from coding theory enters in mixed characteristic when
$p\mid k$. At depth one the phase depends only on the residue of a
unit, yet its values need not be $p$th roots of unity as they would
be for an additive character of the residue field. Using Teichm\"uller
representatives, we apply the bound of Kumar, Helleseth and Calderbank
\cite{KHC} for exponential sums over Galois rings in the form given
by Helleseth and Johansson \cite[p.~40, Theorem~14]{HJ}.
This gives the lower bound~\eqref{depthone} for the average on
this shell. Together with the estimates for deeper shells, it
ensures that the Fourier transform in Theorem~\ref{alllocal}
is nonnegative.

Globally, a minimal subsystem satisfies the rank inequalities
needed both to produce nonsingular local zeros and to pack column
bases. The use of matroid partition in simultaneous diagonal
congruences goes back to Low, Pitman and Wolff \cite{LPW}. For
the circle method under rank or partition hypotheses, see
Br\"udern and Cook \cite[Theorem 1]{BC} and Rome and Yamagishi
\cite[Theorems 1.4 and 1.5]{RY}. We use the packing with unequal
multiplicities so that each column can carry its own scalar
moment. The threshold \eqref{sigma} comes from interpolating
two such moments. The appendix gives an independent algebraic
argument for fields with finitely many power classes.

\subsection{Organization of the paper}

The proofs of Theorems~\ref{A}--\ref{weak} occupy
Sections~\ref{sec:measure}--\ref{sec:integral}.
Section~\ref{sec:measure} introduces the measure-theoretic
criterion for local solubility and treats the case of $\Q_p$.
Section~\ref{sec:wild} extends the argument to arbitrary
nonarchimedean local fields, with particular attention to wild
ramification. Section~\ref{sec:packing} develops the weighted
base-packing argument and establishes the existence of
nonsingular local zeros. Section~\ref{sec:scalar} proves the
mean-value estimates needed for the circle method, which we
apply in Section~\ref{sec:integral} to complete the proofs of
the main theorems.

The last two sections concern the behavior of $D_E(k,r)$ as
the degree grows. Section~\ref{sec:uniform} gives bounds uniform
in the field, while Section~\ref{sec:sharp} determines the sharp
limit superior over a fixed number field and its finite
completions. The appendix gives an independent algebraic
criterion for solubility over arbitrary fields in terms of
finite multiplicative covers.

\section{A measure on powers}\label{sec:measure}

We first work over a nonarchimedean local field $E$. Let $\Ocal$
be its valuation ring, $\pi$ a uniformizer, $v(\pi)=1$, and $q$
the size of the residue field. Write $v(\by)=\min_j v(y_j)$,
with $v(0)=+\infty$. Characters of the additive group $\Ocal$
are continuous, and the conductor of a character is the least $h\ge0$
such that it is trivial on $\pi^h\Ocal$.

\begin{lemma}\label{measure}
For each $j$ suppose that $\mu_j$ is a probability measure on the
$k_j$th powers in $\Ocal$ with
\[
 \int_{\Ocal}\chi(y)\,d\mu_j(y)\ge0
 \quad\text{for every character }\chi,\qquad
 \mu_j(\pi^m\Ocal)\ll q^{-m w_j}\quad(m\ge0).
\]
Here the character integrals are real and $w_j>0$.
If \eqref{weighted} is anisotropic over $E$, then $\sum_j w_j\le r$.
\end{lemma}

\begin{proof}
Multiplying by a scalar, take $A$ integral. Let $Y_j$ be independent
with laws $\mu_j$. Character orthogonality on $(\Ocal/\pi^m)^r$
gives
\[
 \Pp(A\boldsymbol Y\equiv0\bmod\pi^m)
 =q^{-mr}\sum_{\chi}\prod_{j=1}^n
 \int_{\Ocal}\chi(\ba_j y)\,d\mu_j(y)\ \ge\ q^{-mr}.
\]
The trivial character supplies the term $1$ and every other product
is nonnegative.

On the other hand, anisotropy gives a constant $C$ such that
\begin{equation}\label{compact}
 v(A\by)\le v(\by)+C
\end{equation}
for every nonzero vector whose coordinates are the respective
powers. Indeed we can multiply by a common power of $\pi^M$,
$M=\operatorname{lcm}_j k_j$, to arrange $0\le v(\by)<M$.
Such vectors form a compact set, since the powers in $\Ocal$ are
compact. On this set $A\by$ stays away from zero. Consequently, for
$m>C$ the same probability is at most
$\prod_j\mu_j(\pi^{m-C}\Ocal)\ll q^{-m\sum_j w_j}$, with $C$ taken
integral. Letting $m$ tend to infinity proves the lemma.
\end{proof}

Let $\nu$ be a symmetric probability on unit $k$th powers that is
constant on residue classes modulo $\pi^k$ in the sense of having a
density, with respect to additive Haar measure, constant on each such
class. Suppose that every character has $\nu$-average at least $-b$,
where $0<b\le1$. Put $t=b/(1+b)$ and define
\begin{equation}\label{shell}
 \mu=(1-t)\sum_{\ell\ge0}t^\ell
            (y\mapsto\pi^{k\ell}y)_*\nu .
\end{equation}

\begin{lemma}\label{shelllemma}
The measure \eqref{shell} satisfies Lemma~\ref{measure} with
\[
 w=\frac{\log(1/t)}{k\log q}.
\]
\end{lemma}
\begin{proof}
Its mass on $\pi^m\Ocal$ is $t^{\lceil m/k\rceil}$.
For conductors $1\le h\le k$ the Fourier integral is
$(1-t)\int\chi\,d\nu+t\ge0$. At conductor $h>k$ the $\nu$-integral
vanishes by translation invariance under $\pi^k\Ocal$, so the
Fourier integral for $\mu$ is $t$ times the integral for a character
of conductor $h-k$. Induction proves the assertion.
\end{proof}

For $t=1/2$ the first step has a finite-group antecedent in
Tiet\"av\"ainen's proof \cite[Lemma 2]{Tiet} and in its application
by Low, Pitman and Wolff \cite{LPW}. Here the same test is made on
each variable separately at every scale. The use of uniform measure
on entire residue classes matters. A choice of one representative
per class would give no such vanishing for the higher conductors.

\subsection{The two choices of unit measure}
Suppose first that the residue characteristic $p$ does not divide
$k$. Put $H=(\F_q^\times)^k$, $d=(k,q-1)$. Take $\nu$ uniform on
the units reducing to $H$. These are unit powers by Hensel's lemma.
All Fourier integrals of conductor greater than one vanish. For any
nontrivial additive character $\psi$ of $\F_q$,
\begin{equation}\label{gauss}
 \frac{1}{|H|}\sum_{u\in H}\psi(u)
 \ \ge\ -\frac{1+(d-1)\sqrt q}{q-1}.
\end{equation}
Indeed, $-1\in H$ makes the sum real. On $\F_q^\times$, $d\ind_H$
is the sum of the $d$ multiplicative characters trivial on $H$.
The trivial character contributes $-1$ and each remaining Gauss sum
has modulus $\sqrt q$. The latter identity follows on squaring the
modulus and grouping pairs by their quotient.

Now take $E=\Q_p$ and $p\mid k$. Write $a=v_p(k)$. Since $p$ is
odd, $k\ge p^a>2a$. Every element of $1+p^k\Z_p$ is a $k$th power
by Hensel's lemma at $1$. Take $\nu$ to be the average of normalized
additive Haar measure on this ball and its negative. The bound $b=1$
suffices.

For $E=\Q_p$ define
\[
 b_p(k)=
 \begin{cases}
 1 & (p\mid k),\\[2pt]
 -\displaystyle\min_{a\in\F_p^\times}
   \frac{1}{|H|}\displaystyle\sum_{u\in H}\ex(au/p) & (p\nmid k),
 \end{cases}
 \qquad
 L_p(k)=\frac{k\log p}{\log(1+1/b_p(k))},
\]
where $L(k)=\sup_p L_p(k)$ and $\ex(z)=\exp(2\pi i z)$. In the second case the average
over $a$ of the displayed character means is $-1/(p-1)$.
Thus $0<b_p(k)\le1$ in both cases.

\begin{proposition}\label{local}
Over $\Q_p$ a sufficient condition for \eqref{weighted} to have a
nonzero solution is $\sum_j1/L_p(k_j)>r$. For every odd $k\ge3$,
\begin{equation}\label{bound}
 L(k)\le\min\{k^2,\,2k\log_2 k\},\qquad
 \limsup_{\substack{k\to\infty\\ k\ {\rm odd}}}
 \frac{L(k)}{k\log_2 k}\le1 .
\end{equation}
\end{proposition}

\begin{proof}
The first assertion follows from Lemmas~\ref{measure}
and~\ref{shelllemma}. For $p\mid k$ use $L_p(k)=k\log_2 p\le
k\log_2 k$. Otherwise, with $t=b_p(k)/(1+b_p(k))$, we have
\begin{equation}\label{tb}
 t\le \min\left\{\frac12,\frac{1+(k-1)\sqrt p}{p+(k-1)\sqrt p}\right\}.
\end{equation}
The second fraction is at most $p^{-1/k}$, since
\[
 1+(k-1)\sqrt p\le\sum_{i=0}^{k-1}p^{i/k}
\]
by the arithmetic-geometric mean inequality on the last $k-1$
terms. This proves the square bound.

For $p\le k^2$ the other bound follows from $t\le1/2$. For
$p\ge k^2$, put $x=\sqrt p$ and $B(x)=x(x+k-1)/(1+(k-1)x)$.
The logarithmic derivative
\[
 \frac{d\log B}{d\log x}
 =\frac{x}{x+k-1}+\frac{1}{1+(k-1)x}
\]
is increasing for $x\ge1$, as one sees by differentiation.
Since $B(1)=1$ and $B(k)\ge2$, we have
$\log B(x)/\log x\ge\log 2/\log k$. Apply \eqref{tb}.

Finally fix $\delta>0$. For $p\le k^{1+\delta}$ one has
$L_p(k)\le (1+\delta)k\log_2 k$. For $p>k^{1+\delta}$
and $k$ large in terms of $\delta$, the subgroup $H$ has order at
least $(p-1)/k\ge p^{\delta/(2+2\delta)}$. By the exponential sum
theorem of Bourgain, Glibichuk and Konyagin \cite{BGK}, its normalized
nontrivial additive character sums have modulus at most
$p^{-c_\delta}$ for some $c_\delta>0$ and all sufficiently large $p$.
Hence $L_p(k)\le k/c_\delta$ in this range. Let $\delta$ decrease
to zero.
\end{proof}

\begin{remark}[Even degrees]
For even $k\ge4$ the proof of Proposition~\ref{local} still gives
$D_{\Q_p}(k,r)<rk^2$ if $-1\in(\Q_p^\times)^k$. The unit powers are then
symmetric, and $p$ is odd since $-1$ is not a square modulo~$4$.
If $p\nmid k$, the arithmetic-geometric mean inequality
following \eqref{tb} is strict, so $t<p^{-1/k}$. If $p\mid k$,
Hensel's lemma applies since $k>2v_p(k)$. Taking $\nu$ uniform
on $\pm(1+p^k\Z_p)$ in Lemma~\ref{shelllemma} with $b=1$ gives
$D_{\Q_p}(k,r)\le rk\log_2 p<rk^2$.

The hypothesis on $-1$ is essential for this argument.
Fourier inversion on the finite quotients of $\Z_p$
shows that a probability measure with nonnegative Fourier transform
is symmetric. If $-1$ is not a $k$th power, the only $k$th power
whose negative is also a $k$th power is zero. Thus the only
such measure on powers is $\delta_0$, which fails the decay
condition in Lemma~\ref{measure}.
\end{remark}

\subsection{An exact local value}
There is a simple case in which the measure gives the exact
answer. Suppose $p\nmid k$ and $(\F_q^\times)^k=\F_{q_0}^\times$
for a subfield. Writing $l=[\F_q:\F_{q_0}]$, one has
\[
 D_E(k,r)=rkl .
\]
Indeed, the means on the subgroup are $1$ or $-1/(q_0-1)$,
so Lemma~\ref{shelllemma} applies with $t=1/q_0$.
For the reverse inequality choose units $b_1,\ldots,b_l$
lifting a basis over the subfield. In the form
$\sum_{i=0}^{k-1}\pi^i\sum_{j=1}^l b_j x_{ij}^k$ the terms
of least valuation in any nontrivial evaluation occur at a
single $i$ and cannot cancel by linear independence on reduction.
Take $r$ disjoint copies. For instance when $q=2^l$ and
$k=q-1\ge3$ the exact value is $rk\log_2(k+1)$.

In equal characteristic this formula holds also when $p\mid k$.
In fact write $k=dP$ with $P$ the full $p$-part of $k$. Then
$D_E(k,r)=D_E(d,Pr)$. Expand each coefficient uniquely in the
form $\sum_{i=0}^{P-1}\pi^i c_i^P$ in $E=\F_q((\pi))$. Each
equation of degree $k$ now amounts to $P$ equations of degree
$d$, and conversely. The residue power group is unchanged, and
$d=1$ is immediate by linear algebra.

\subsection{Sharpness}
We recall the obstruction of Chowla and Shimura \cite{CS,Tiet}.
Let $p\equiv3\bmod4$ be prime, $k=(p-1)/2\ge3$ and
$m=\lfloor\log_2 p\rfloor$. The form
\begin{equation}\label{lower}
 \sum_{a=0}^{k-1}p^a\sum_{b=0}^{m-1}2^b x_{ab}^k
\end{equation}
is anisotropic over $\Q_p$. If some variable is nonzero, the terms
of least valuation all come from one $a$, since the valuation in the
$a$th row is congruent to $a$ modulo $k$. After removing the least
power of $p$, their residues add to a nonempty signed sum of distinct
powers of two. Its absolute value lies between $1$ and $2^m-1<p$.
Taking $r$ disjoint copies gives $rkm$ variables and works over
$\Q$ as well. By Mirsky's theorem on shifted primes \cite{Mirsky},
infinitely many primes $p$ have $p-1$ square-free. Apart from
$p=2$ these satisfy $p\equiv3\bmod4$, and $(p-1)/2$ is odd
and square-free. Since $m=\log_2 k+O(1)$, this proves both lower
bounds in Theorem~\ref{B}, even with the stated restriction on $k$.

In particular, for odd $k\ge3$ with $2k+1$ prime we have
$D_{\Q}(k,r)\ge rk\lfloor\log_2(2k+1)\rfloor$. For $k=3$,
\eqref{lower} becomes $\sum_{i=0}^2 7^i(x_i^3+2y_i^3)$, giving
$D_{\Q}(3,r)\ge6r$.

\begin{samepage}
In even degree the local bound $n>rk^2$ would be sharp.
For an odd prime $p$ and $k=p-1$, consider the form of
Davenport and Lewis \cite{DL1}
\[
 F(\bx)=\sum_{i=0}^{k-1}p^i\sum_{j=1}^k x_{ij}^k.
\]
At any nonzero vector the terms of least valuation lie in one
row. After division by the corresponding power of $p$, each of
these terms is $1$ modulo $p$ by Fermat's little theorem. There
are at most $p-1$ of them, so they cannot cancel. Taking $r$
disjoint copies gives $D_{\Q_p}(k,r)\ge rk^2$.
\par
\end{samepage}

\section{Wild powers and the local theorem}\label{sec:wild}

In a highly ramified extension the unit powers need not contain
a ball of depth $k$. In equal characteristic they can have empty
interior. We keep the geometric distribution of valuations in
\eqref{shell}, but take the actual distribution of the power of
a random unit. The point is to control the few shells on which a
character can have negative mean.

\begin{theorem}\label{alllocal}
Let $E$ be any nonarchimedean local field. For odd $k\ge3$ put
\[
 \mu(k)=
 \begin{cases}
  26/9 & k=3,\\
  24/5 & k=5,\\
  k-1 & k\ge7.
 \end{cases}
 \qquad t=q^{-1/\mu(k)} .
\]
Let $U$ be a uniform unit and let $J$ be independent of $U$, with
$\Pp(J=i)=(1-t)t^i$ for $i\ge0$. The law of $(\pi^J U)^k$ has
nonnegative Fourier transform. Consequently \eqref{weighted}
has a nonzero solution over $E$ if
\[
 \sum_j\frac{1}{k_j\mu(k_j)}>r .
\]
\end{theorem}

The implication follows from Lemma~\ref{measure}, since the mass
of $\pi^m\Ocal$ is $t^{\lceil m/k\rceil}$. If $p\nmid k$, Hensel's
lemma and invariance of Haar measure on the units show that $U^k$
has the law used in \eqref{gauss}. We verify the numerical bound
for that case together with the depth-one estimate below.

We now assume $p\mid k$ and write $k=dP$, $P=p^a$, $a\ge1$, $p\nmid d$.
In particular $p$ is odd. Fix an additive character $\chi$ of $\Ocal$.
Let $H=(\F_q^\times)^d$ and let $\mathcal U$ be its inverse image in
$\Ocal^\times$. The variable $U^d$ is uniform on $\mathcal U$. Put
\[
 \chi_i(z)=\chi(\pi^{ki}z),\qquad
 V_i=\frac{1}{\meas(\mathcal U)}
       \int_{\mathcal U}\chi_i(x^P)\,dx ,
\]
where $\meas(\Ocal)=1$. All the $V_i$ are real by symmetry. Our aim
is to prove $(1-t)\sum_{i\ge0}t^i V_i\ge0$.

\subsection{The relevant depths}
For $0\le b\le a$ put
\[
 f_{b,i}(z)=\chi_i(p^{a-b}z^{p^b}),\qquad
 D_b=\min\{h\ge0:f_{b,0}=1\ \text{on }\pi^h\Ocal\}.
\]
The definition uses the integer $p$ in $E$, so in equal
characteristic all the $D_b$ with $b<a$ are zero. The corresponding
depth for $f_{b,i}$ is precisely
$\max(0,D_b-di p^{a-b})$, by substitution. Define
\[
 m_i=\max\big(\{0\}\cup
    \{D_b-di p^{a-b}:0\le b\le a\}\big),\qquad
 N=\min\{i:m_i=0\}.
\]
For $i<N$ let $C_i$ and $B_i$ be the least and greatest indices
attaining the maximum. The distinct slopes give
\begin{equation}\label{slopes}
 B_i\le C_j\quad(i<j<N),\qquad
 N-i\le \lceil m_i/d\rceil .
\end{equation}
For the first inequality compare the two affine functions at $i$
and $j$. An index with more negative slope cannot overtake one with
less negative slope. The second follows since the depth decreases
by at least $d$ until it reaches zero, with the final step truncated
at zero. For $i\ge N$ one has $V_i=1$.

\subsection{A shell of depth one}
If $m_i=1$, then
\begin{equation}\label{depthone}
 V_i\ge -\frac{1+(d p^{a-C_i}-1)\sqrt q}{q-1}.
\end{equation}
To see this, first note that $f_{a,i}(x)$ depends only on the
residue of $x$. In expanding $(x+z)^P$ for $z\in\pi\Ocal$, the
term with $z^j$, $1\le j<P$, has the form
\[
 c\,p^{a-b}(x^{(P-j)/p^b}z^{j/p^b})^{p^b},
 \qquad b=v_p(j),\quad c\in\Z,\quad p\nmid c,
\]
because $v_p\binom{p^a}{j}=a-v_p(j)$. It contributes trivially,
as does $z^P$, by the depth definitions.

In equal characteristic the resulting phase before restriction to
$H$ is an additive character on $\F_q$ and \eqref{gauss} suffices.
In mixed characteristic use the Teichm\"uller representatives $T$
in the maximal unramified subfield $E_0$. The restriction of $\chi_i$
to $\Ocal_{E_0}$ is trivial on $p^{a-C_i+1}\Ocal_{E_0}$.
Indeed, if $C_i=0$, $f_{0,i}$ is trivial on $\pi\Ocal$.
If $C_i>0$, $f_{C_i-1,i}$ is identically one on $\Ocal$.
In the latter case use that raising to $p^{C_i-1}$ permutes $T$
and that $T$ spans $\Ocal_{E_0}$ over $\Z_p$.

A trivial restriction gives $V_i=1$. Otherwise let $p^b$ be its
exact modulus, $1\le b\le a-C_i+1$. Perfection of the unramified
trace pairing expresses it as a trace character with unit multiplier.
Since $p\nmid d$, the monomial with this unit coefficient is
$p$-reduced and nondegenerate. Indeed its reduction has positive
degree prime to $p$ and cannot be of the form $g^p-g+c$.
The bound of Kumar, Helleseth and Calderbank \cite{KHC},
in the form of \cite[Theorem 14]{HJ}, with weighted degree
$dp^{b-1}$, gives
\[
 \left|\sum_{u\in T}\chi_i(u^d)\right|
 \le(dp^{b-1}-1)\sqrt q .
\]
Here $u\mapsto u^P$ permutes $T$, and hence averaging over
$u\in T\setminus\{0\}$ gives precisely $V_i$. Removing the term
at zero proves \eqref{depthone}.

\subsection{Cancellation on deeper shells}
Fix $i<N$ with $m=m_i\ge2$ and write
\[
 U_b=p^{a-b},\qquad m_b^*=\max(0,D_b-diU_b),\qquad
 C=C_i,\quad B=B_i .
\]
Thus $m_b^*$ is the depth of $f_{b,i}$. We shall need both estimates
in the next lemma when the degree tends to infinity.

\begin{lemma}\label{branch}
If $C=B$ then $V_i=0$. If $C<B$, set $u=U_B$, $v=p^{B-C}$.
There is an integer $h\ge1$ such that
\begin{align}
 |V_i|&\le \frac{d(v-1)}{q-1}\min\{1,u q^{1-h}\},\label{deep}\\
 d(N-i-1)&\le h\max\{2,1+u/(p-1)\}.\label{length}
\end{align}
For $k=p$ and $C<B$ one may take $h=\lfloor m/2\rfloor$.
If also $m=3$, the bound in \eqref{deep} gains a factor $q^{-1/2}$.
\end{lemma}

\begin{proof}
For $L<m$ with $pL\ge m$, each $f_{b,i}$ restricts
to an additive character of $\pi^L\Ocal$. Indeed, every cross term
of $p^{a-b}(z+w)^{p^b}$ is an integral multiple of
$p^{a-c}y^{p^c}$ with $c<b$ and $v_E(y)\ge p^{b-c}L\ge m$.
Here $v_E$ denotes the valuation. Fix a character $\psi$ of
conductor $m$ and put $\ell=m-L$. Write
\[
 f_{b,i}(z)=\psi(\lambda_b z)\quad (z\in\pi^L\Ocal),\qquad
 v_E(\lambda_b)=m-m_b^*\quad(m_b^*>L),
\]
taking $\lambda_b=0$ otherwise. This parametrization follows by
counting characters, since the kernel of the parameter map on
$\Ocal$ is $\pi^\ell\Ocal$. The valuation follows by restriction
to smaller balls.

First let $C=B$ and take $L=\lceil m/2\rceil$. In the expansion
of $(x(1+z))^P$ for a unit $x$ and $z\in\pi^L\Ocal$, only terms
of index $p^b$ can affect the phase apart from the constant term.
Indeed an index $s p^b$ with $p\nmid s$ and $s\ge2$ involves
$f_{b,i}(x^{U_b}z^s)$, which is one. Thus the change in phase is
the character
\[
 \psi\left(z\sum_b \frac{\binom P{p^b}}{p^{a-b}}
                            \lambda_b x^{U_b}\right).
\]
The integer quotients are units and exactly one $\lambda_b$ is
a unit. Averaging over $z$ gives zero. The integral defining $V_i$
is invariant under this multiplicative translation, as required.

Now let $C<B$. We are in mixed characteristic, since only $b=a$
can have positive depth in equal characteristic. Write $e=v_E(p)$
and let $H_i$ be the conductor of $\chi_i$. The depths at $0$ and
$B$ give
\[
 H_i\le ae+m,\qquad H_i>(a-B)e+p^B(m-1).
\]
In particular $Be>p^B(m-1)-m\ge B(m-1)$, since $B\ge1$,
$p^B\ge 2B+1$ and $m\ge2$. Thus $e\ge m$. We can take
\[
 L=\max\{\lceil m/p\rceil,\lceil m_a^*/2\rceil\}.
\]
On $\pi^L\Ocal$ the additive characters just constructed are
trivial on $p\pi^L\Ocal$. The binomial formula now gives
\begin{equation}\label{logphase}
 \chi_i\big((x(1+z))^P-x^P\big)=\psi\big(\Pi(x)F(z)\big),\qquad
 \Pi(X)=\sum_b\lambda_b X^{U_b},\quad
 F(Z)=\sum_{s=1}^{p-1}\frac{(-1)^{s-1}}s Z^s .
\end{equation}
For clarity, an index $j=sp^b$ with $p\nmid s$ contributes
trivially when $s\ge p$. For $1\le s<p$ its binomial quotient is
\[
 \frac{\binom Pj}{p^{a-b}}=\frac1s\binom{P-1}{j-1}
       \equiv\frac{(-1)^{s-1}}s\pmod p ,
\]
by expanding $(1+Z)^{P-1}$ modulo $p$. For $b=a$ the terms
$s\ge2$ inserted in \eqref{logphase} are trivial since
$2L\ge m_a^*$. This proves the identity. The map $F$ is a
measure-preserving bijection of $\pi^L\Ocal$, since it is an
isometry and induces a permutation at every finite level.
Averaging over $z$ leaves only those $x$ for which
$\Pi(x)\equiv0\bmod\pi^\ell$.

We count these $x$ one digit at a time. Set
\[
 W=\max_b\frac{m_b^*-L}{U_b},\qquad h=\lceil W\rceil .
\]
For $0\le w<h$ let $C(w),B(w)$ be the extreme indices maximizing
$m_b^*-wU_b$. This maximum exceeds $L$. Consequently the least
valuation of a coefficient of $\Pi(\pi^w X)$ is
$m-\max_b(m_b^*-wU_b)<\ell$. Divide by the corresponding power
of $\pi$ and reduce. The result is an additive polynomial which,
after extracting a $p^{a-B(w)}$th power, is separable of degree
$p^{B(w)-C(w)}$.

Since $e\ge m$, $\Pi$ is additive modulo $\pi^\ell$. In a class
modulo $\pi^w$ containing a solution, subtract one such solution.
The next digit of the difference must be a root of the polynomial
just obtained. At $w=0$ there are at most $v-1$ nonzero choices
for the first digit of a unit solution. At subsequent steps the
product of the bounds is at most $p^{a-B}=u$, since
$B(w)\le C(w+1)$ by the slope comparison in \eqref{slopes}.
Thus the volume is at most $(v-1)\min(q^{-1},u q^{-h})$.
Division by $\meas(\mathcal U)\ge(q-1)/(dq)$ gives \eqref{deep}.

To relate this count to the number of shells left, observe that
\[
 d(N-i-1)\le\max_b\frac{m_b^*-1}{U_b}\le W+L-1 .
\]
If $L=\lceil m/p\rceil$ then $(p-1)(L-1)\le m-L\le uW$.
If $L=\lceil m_a^*/2\rceil$ then $L-1\le m_a^*-L\le W$.
These alternatives prove \eqref{length}.

Finally if $k=p$ and $C<B$, both depths equal $m$, so
$L=\lceil m/2\rceil$ and $h=\lfloor m/2\rfloor$. For $m=3$,
on a contributing class $x+\pi\Ocal$ the phase increment is
\[
 \chi_i\left(px^{p-1}\pi z+\pi^p z^p\right)
 \chi_i\left(\tbinom p2 x^{p-2}\pi^2z^2\right).
\]
Indeed $z\mapsto\chi_i(pz)$ has conductor three. The first factor
is additive in $z$ by the same conductor condition and the second
is a nontrivial quadratic phase modulo $\pi$. The mean is zero
if the first character is nontrivial on $\pi\Ocal$ and otherwise
has modulus $q^{-1/2}$ by the quadratic Gauss sum formula.
\end{proof}

\subsection{Summing the contributions}
Write $\mu=\mu(k)$, $\alpha=1/\mu$ and $S=(q-1)/(q^\alpha-1)$.
The shells $i\ge N$ contribute $t^N$ in all. It suffices to show
\[
 \sum_{i<N} A_i\le1,\qquad
 A_i=(q^\alpha-1)q^{\alpha(N-i-1)}\max(0,-V_i).
\]
We will charge a deep shell to $p^{-C_i}-p^{-B_i}$ and a possible
last shell of depth one to $p^{-C_i}$. By \eqref{slopes} these
quantities sum to at most one. For cubics we will combine the last
two estimates.

\paragraph{Depth one.}
Put $k'=k/p^{C_i}$. By \eqref{depthone} and $i=N-1$,
\[
 A_i\le\min\{q^\alpha-1,(1+(k'-1)\sqrt q)/S\}.
\]
For $C_i=0$ we need a bound of one. This is also the required
estimate in the tame case, by \eqref{gauss} and the proof of
Lemma~\ref{shelllemma}. For $k\ge5$ it follows from the proof
of \eqref{tb} with $q$ in place of $p$, since
$2\log_2 k\le\mu$ (check $5,7$ and differentiate for $k\ge7$).
When $k=3$, use $q^\alpha<2$ for $q\le7$. At $q=8$ we are in
the tame case and the cube map on the residue units is bijective.
For $q\ge9$ use the increasing ratio $\log B(x)/\log x$ from
the proof of Proposition~\ref{local}, with $x=\sqrt q$, since
$B(3)=15/7>9^{9/26}$.

Suppose $C_i\ge1$. By convexity of $\sinh$ on the positive axis,
\[
 S\ge 1+(\mu-1)\sqrt q ,
 \qquad \frac{S-1}{\sqrt q}
   =\frac{\sinh((\mu-1)y)}{\sinh y},\quad y=\frac{\log q}{2\mu}.
\]
In particular $S\ge k$, since $q\ge3$ and $\mu\ge k-1$ for $k\ge5$
(the cubic case follows directly). If $k'=1$ this proves
$A_i\le 1/S\le p^{-C_i}$. Otherwise $k'\ge3$ and $k\ge9$.
For $q\ge4$ the same estimate gives
$S\ge p^{C_i}(1+(k'-1)\sqrt q)$, since
$(p^{C_i}-1)(1-q^{-1/2})\ge1$. For $q=3$ use convexity to get
$3^{1/(k-1)}-1\le2/(k-1)\le 3/k\le k'/k=p^{-C_i}$.

\paragraph{Depth at least two.}
It remains to treat $C=C_i<B_i=B$. Put
$R=\max(2,1+u/(p-1))/d$. Lemma~\ref{branch} gives
\begin{equation}\label{cost}
 A_i\le\frac{du(v-1)}S q^{1-h+\alpha R h},\qquad
 du(v-1)=k(p^{-C}-p^{-B}).
\end{equation}
For $k\ge9$, $R\le1+k/6$ and the exponent is at most
$(1+k/6)/(k-1)$. By the arithmetic-geometric mean inequality,
\[
 S\ge(k-1)q^{(k-2)/(2(k-1))}
 \ge (k-1)q^{1/8+(1+k/6)/(k-1)}
 \ge k q^{(1+k/6)/(k-1)},
\]
using $3^{1/8}>9/8$. For $k=7$ one has $p=7$, $R=2$ and
$S\ge6q^{5/12}\ge7q^{1/3}$. This proves the desired bounds.

For $k=3,5$ one has $k=p$, $R=2$. If $h\ge2$ the exponent in
\eqref{cost} is at most $4\alpha-1$. For $h=1$ it may be replaced
by $\alpha$ when $m=2$, by \eqref{slopes}, and by $2\alpha-1/2$
when $m=3$, by the last part of Lemma~\ref{branch}. For $k=5$
all three exponents are at most $5/24$, and
$S\ge 4q^{3/8}\ge5q^{5/24}$ by comparison with $\mu=4$.
For $k=3$ they are at most $5/13$. There is only one possible
tie. Any subsequent depth-one shell has $k'=1$, so the combined
cost is at most
\[
 (2q^{5/13}+1)/S\le1 .
\]
Indeed, with $z=q^{1/26}$ the last inequality becomes
$z^{17}-2z^{10}+2z-1\ge0$. Its expansion in $z-1$ starts with
$-(z-1)+46(z-1)^2$, all higher coefficients are positive, and
$z\ge3^{1/26}>1+1/26$. This finishes the proof of
Theorem~\ref{alllocal}.

\newcommand{\bz}{\boldsymbol z}
\section{Column bases and nonsingular zeros}\label{sec:packing}

Let $K$ be a number field. Choose rational numbers $s_j>1$. Give
column $j$ the weight $w_j=1/s_j$ and write
$\wt(I)=\sum_{j\in I}w_j$ for a set of column indices. We will use
the condition
\begin{equation}\label{strict}
 \wt\{j:\ba_j\notin V\}>\codim V
 \qquad(V\subsetneq K^r\text{ a linear subspace}).
\end{equation}

\begin{lemma}\label{selection}
Suppose that $\sum_j w_j>r$. Either a column vanishes or we may
set some variables equal to zero and choose coordinates on the
span of the remaining columns so that \eqref{strict} holds, with
$r$ replaced by the dimension of that span.
\end{lemma}
\begin{proof}
Choose a subspace $W$ of smallest dimension for which the columns
in $W$ have weight greater than $\dim W$. These columns span $W$.
If $\dim W=0$ there is a zero column. Otherwise the columns in
each proper subspace $V$ of $W$ have weight at most $\dim V$.
Subtraction gives the result.
\end{proof}

The criterion in the lemma only involves spans of subsets of
columns. Thus whenever a strict weight inequality of this kind
holds, the $s_j$ may be increased slightly to rational numbers
while retaining all the inequalities.

Condition \eqref{strict} persists over any extension field. Given a
proper subspace over the extension, replace it by the span of the
columns it contains. This leaves the weight unchanged and can only
increase the codimension. Ranks of matrices over $K$ are unchanged
by extension.

\begin{lemma}\label{nonsing}
Suppose \eqref{strict} holds. Assume at every finite completion
that each system on a subset of the variables, with arbitrary
coefficients in that completion and $b$ equations, $1\le b\le r$,
has a nontrivial zero if the subset has weight greater than $b$.
Then $\boldsymbol F$ has a zero of Jacobian rank $r$ over every
completion. Zeros of this rank with all coordinates nonzero are
dense in every local zero set.
\end{lemma}

\begin{proof}
In characteristic zero the Jacobian rank is the dimension of the
span of columns with $x_j\ne0$. Over $\R$ or $\C$, deleting any one column
leaves a spanning set, by \eqref{strict}. The kernel of $A$ is
therefore contained in no coordinate hyperplane. Choose a vector
in this kernel with all coordinates nonzero and take the respective
odd roots.

At a finite place $v$ we argue by induction on $r$. The local hypothesis and \eqref{strict} for $V=0$ give a
nonzero solution on the nonzero columns alone. Set all other
coordinates to zero. Let $W$ be the span of the columns with
nonzero coordinates, of dimension $d\ge1$. If $d=r$ this proves
the assertion, including the base case.

If $d<r$, project the columns outside $W$ to $K_v^r/W$.
The strict inequalities for this system follow by taking inverse
images of proper subspaces. It has coordinates in $K$ in a
suitable basis, since $W$ is spanned by columns over $K$.
By induction there is a solution $\bz$ of rank $r-d$ in the quotient.
Thus the sum of the corresponding terms upstairs is a vector
$\bu\in W$. Replacing $z_j$ by $\pi^{hM/k_j}z_j$, with $\pi$ a uniformizer and
$M=\operatorname{lcm}_j k_j$, replaces this vector by
$\pi^{hM}\bu$ without changing the quotient rank.

In the original solution choose $d$ nonzero coordinates whose
columns form a basis of $W$. Varying these coordinates, with
all remaining coordinates in $W$ fixed, gives a map into $W$
with invertible differential at that solution. Its image contains
a neighbourhood of zero by the local inverse function theorem.
For large $h$ we can therefore obtain $-\pi^{hM}\bu$ while keeping
the chosen coordinates nonzero. The two groups of coordinates
together give the required rank.

The same argument shows that zeros of full rank are dense among
all local zeros. At a zero with support span of dimension between
$1$ and $r-1$, use the quotient construction with scaling tending
to zero, also at the archimedean places. If only zero columns are
active, leave them fixed and scale a full rank solution on the
other columns towards zero. At a full rank zero the remaining
zero coordinates may be perturbed to be nonzero by the inverse
function theorem.

\end{proof}

In particular the local hypothesis holds for $s_j\ge k_j\mu(k_j)$
by Theorem~\ref{alllocal}, or for $s_j\ge L(k_j)$ over $\Q$ by
Proposition~\ref{local}. The following version of base packing
is the column-weighted analogue of \cite[Lemmas 1--3]{LPW}.

\begin{lemma}\label{pack}
Assume \eqref{strict} with $\ge$ in place of $>$, and choose
a positive integer $D$ for which all $D/s_j$ are integers.
There are $D$ column bases $B_1,\ldots,B_D$, with repetition
allowed, in which index $j$ occurs at most $D/s_j$ times in total.
\end{lemma}
\begin{proof}
Make $D/s_j$ copies of column $j$. By Edmonds' matroid partition
theorem \cite{Ed} in its base packing form, $D$ disjoint bases
exist if the complement of every set of rank $b$ contains at
least $D(r-b)$ copies. This follows from the assumed inequalities applied
to the span when $b<r$, and is automatic for $b=r$.
\end{proof}

The reason for using copies can be seen in the following inequality.
For numbers $0\le u_j\le1$,
\begin{equation}\label{holder}
 \prod_{j=1}^n u_j
 \le\prod_{\ell=1}^D
      \left(\prod_{j\in B_\ell} u_j^{s_j}\right)^{1/D}.
\end{equation}
It allows us to use a different one-dimensional moment on each
column and still apply H\"older's inequality with equal exponents.

\newcommand{\HH}{\mathcal H}
\newcommand{\OO}{\mathcal O}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathrm E}
\newcommand{\N}{\mathrm N}
\newcommand{\frq}{\mathfrak q}
\newcommand{\fri}{\mathfrak b}
\newcommand{\frd}{\mathfrak d}
\section{A scalar moment over number fields}\label{sec:scalar}

We need the concentration of one absolute moment on small major
arcs. The rational theory includes the work of Bourgain, Demeter
and Guth \cite{BDG}, Wooley \cite{War} and Bourgain \cite{Bou}.
For number fields our starting point is Wooley's mean value
theorem \cite{NEC}. We give the details of the spacing and
completion argument of Davidson and Wooley
\cite[Lemma 11.1, especially (11.2a)]{DW} for the cutoffs and
residue classes needed here. The gain from interpolation will
be useful at every odd degree, including three.

\subsection{Notation and statement}
Let $K$ have degree $D_0$, ring of integers $\OO$ and different
$\frd$. Put
\[
 V=K\otimes_\Q\R=\prod_{v\mid\infty} K_v,\quad
 \T=V/\frd^{-1},\quad \HH=K/\frd^{-1},\quad
 \E(z)=\ex(\Tr_{V/\R}(z)).
\]
Here $\T$ is the trace torus, with dual $\OO$,
and $\HH$ its torsion subgroup. For integration in the physical
variable use Haar measure $dx$ on $V$ giving $\OO$ covolume one,
and in the frequency variable use the dual measure, giving
$\frd^{-1}$ covolume one. Thus $\T$ has total measure one.
Use the usual absolute value or complex modulus at infinity,
$d_v=[K_v:\R]$, and $\|x\|=\max_v|x_v|$.
Write $\N\frq=|\OO/\frq|$ for the norm of an integral ideal.

Fix a smooth function $w\ge0$ of compact support on $V$ which is
a product over the infinite places, each factor supported away
from zero. Let $\rho$ be the indicator of a class modulo a fixed
nonzero integral ideal $\fri$, allowing $\fri=\OO$. For $P\ge2$,
put $X=P^{D_0}$ and
\[
 f(\theta)=\sum_{x\in\OO} w(x/P)\rho(x)\E(\theta x^k),\qquad
 I(\beta)=\int_V w(u)\E(\beta u^k)\,du .
\]
For $\gamma\in\HH$, its conductor $\frq$ is the ideal of $b\in\OO$
with $b\gamma=0$ in $\T$. Let $T(\gamma)$ be the average of
$\rho(x)\E(\gamma x^k)$ over $\OO/\fri\frq$. We always take the
ordinary average over all classes, including the classes on which
$\rho$ is zero. Write $\den\gamma$ for its additive order, so
$\den\gamma\le\N\frq$. For $Q\ge1$, put
\[
 \mM_k(Q;P)=
 \bigcup_{\substack{\gamma\in\HH\\\den\gamma\le Q}}
 \{\gamma+\beta:\|\beta\|\le Q P^{-k}\}\ \subset\T,
 \qquad \mm_k(Q;P)=\T\setminus\mM_k(Q;P).
\]

\begin{proposition}\label{scalar}
Let $k\ge3$ and $s>\threshold(k)$. For some $\delta>0$
and $1\le Q\le P^{1/4}$,
\begin{align}
 \int_{\T}|f|^s&\ll X^{s-k},&
 \int_{\mm_k(Q;P)}|f|^s&\ll X^{s-k}Q^{-\delta},\label{full}\\
 \sum_{\gamma\in\HH}(\den\gamma)^\delta |T(\gamma)|^s&<\infty,&
 \int_V (1+\|\beta\|)^\delta |I(\beta)|^s\,d\beta&<\infty.\label{summable}
\end{align}
Uniformly on the major arcs, for every $A>0$,
\begin{equation}\label{mapprox}
 X^{-1}f(\gamma+\beta)=T(\gamma)I(P^k\beta)+O_A(P^{-A}).
\end{equation}
\end{proposition}

\subsection{Separated translates}
Call $\theta$ separated if
\begin{equation}\label{separate}
 \operatorname{dist}(k\theta y,\frd^{-1})>P^{1-k}
 \quad\text{for every }0\ne y\in\OO,\quad\|y\|\le2P.
\end{equation}
Write $\mathcal L$ for this set. For $1\le b<k$ we prove
\begin{equation}\label{sepmoment}
 \int_{\mathcal L}|f/X|^{k(k+1)}\ll X^{-k-1+\e},\qquad
 \int_{\T}|f/X|^{b(b+1)}\ll X^{-b+\e}.
\end{equation}
Here and below the constants may depend on the field, all fixed
data and $\e$.

We recall two facts used in the proof. If $G$ is a trigonometric
polynomial on $\T$ with frequencies of size at most $C H$, and
the $\xi_j$ are separated by at least $H^{-1}$, then
\begin{equation}\label{sampling}
 \sum_j |G(\xi_j)|^2\ll_C H^{D_0}\int_\T |G|^2
 \qquad(H\ge1).
\end{equation}
Indeed, reproduce $G$ by convolution with the periodization of a
Schwartz kernel $H^{D_0}\Phi(H\,\cdot)$ whose Fourier multiplier is
one on the frequency box. Cauchy--Schwarz against the absolute
kernel, followed by the packing bound for its translates, proves
\eqref{sampling}. The packing bound follows by summing the rapid
decay over concentric shells of thickness $H^{-1}$. The single
point estimate in several coordinates with different bandwidths
also follows directly by Cauchy--Schwarz on the Fourier coefficients.

Second, by \cite[Theorem 15.1]{NEC}, for distinct positive integer
exponents $j_1,\ldots,j_b$, $2s_0=b(b+1)$ and $|a_x|\ll1$,
\begin{equation}\label{vmvt}
 \int_{\T^b}\left|
 \sum_{\substack{x\in\OO\\\|x\|\le CP}} a_x
 \E\Big(\sum_{\ell=1}^b\alpha_\ell x^{j_\ell}\Big)
 \right|^{2s_0}\,d\bal\ll X^{s_0+\e}.
\end{equation}
The Wronskian is nonzero. In an integral basis the summation region
is contained in a box of side $O(P)$, and one extends the weights
by zero. For $b=1$ orthogonality alone suffices.

For the second estimate in \eqref{sepmoment} apply the
single point bound in the coefficients of $x,\ldots,x^{b-1}$
to the $s_0$th power of the sum with exponents $1,\ldots,b-1,k$.
The list of lower powers is empty for $b=1$. The cost is
$O(X^{b(b-1)/2})$. Integrate the last coefficient and use
\eqref{vmvt}, then divide by $X^{2s_0}$.

For the first inequality write $2s_0=k(k+1)$. Insert coefficients
$\alpha_1,\ldots,\alpha_{k-2}$ of $x,\ldots,x^{k-2}$ in $f$,
calling the resulting sum $F(\bal,\theta)$. As before,
\[
 |f(\theta)|^{2s_0}
 \ll X^{(k-2)(k-1)/2}\int_{\T^{k-2}}
               |F(\bal,\theta)|^{2s_0}\,d\bal .
\]
Translate the variable by writing $x=z-y$,
where $y\in\fri$, $\|y\|\le P$. Thus $\rho(z-y)=\rho(z)$. On expanding the powers, the
coefficient of $z^k$ is $\theta$ and that of $z^{k-1}$ is
$-k\theta y$. The coefficients of the first $k-2$ powers are
an affine triangular change of $\bal$ with diagonal entries one,
preserving Haar measure. The constant phase has modulus one.

We can remove the dependence on $y$ from the weight before summing
over $y$. Restrict $z$ to $\|z\|\le CP$ with a fixed sufficiently
large $C$, and use Fourier inversion on $w((z-y)/P)$.
H\"older's inequality with the finite measure
$|\widehat w(\xi)|\,d\xi$ bounds the integral in $\bal$ by
\[
 \ll_w \int_V |\widehat w(\xi)|
   \int_{\T^{k-2}}|G(\bal,-k\theta y,\theta,\xi)|^{2s_0}\,d\bal\,d\xi ,
\]
where
\[
 G(\bal,\lambda,\theta,\xi)=
 \sum_{\substack{z\in\OO\\\|z\|\le CP}}
 \rho(z)\E\left(\xi z/P+\sum_{j\le k-2}\alpha_jz^j
                 +\lambda z^{k-1}+\theta z^k\right).
\]
Average over the $\asymp X$ choices of $y$. On $\mathcal L$,
\eqref{sampling} applied to $G^{s_0}$ in $\lambda$, with
$H=P^{k-1}$, replaces this average by the integral in $\lambda$
at cost $O(X^{k-2})$. Integrate in $\theta$, enlarge its domain to
$\T$, and apply \eqref{vmvt} uniformly in $\xi$. The total is
\[
 \ll X^{(k-2)(k-1)/2+k-2+s_0+\e}=X^{k^2-1+\e}.
\]
Dividing by $X^{2s_0}$ gives the first estimate in \eqref{sepmoment}.

Take $b=k-h$ for a maximizing $h$ in \eqref{sigma}. The line
joining the two moment estimates, with the saving measured in
powers of $X$, reaches a saving of $k$ when the smaller moment
has weight $1/(h+1)$. The corresponding order is
\[
 k(k+1)-\frac{k(k+1)-b(b+1)}{h+1}=\threshold(k).
\]
Thus for $s>\threshold(k)$, H\"older's inequality and the trivial
bound $|f|\ll X$ give, for some $\eta>0$,
\begin{equation}\label{interpolated}
 \int_{\mathcal L}|f/X|^s\ll X^{-k-\eta}.
\end{equation}

\subsection{Completion}
For $\gamma$ of conductor $\frq$ and
$\lambda\in(\fri\frq)^{-1}\frd^{-1}$, let $T(\gamma,\lambda)$
be the average of
$\rho(x)\E(\gamma x^k+\lambda x)$ modulo $\fri\frq$.
We shall use
\begin{equation}\label{complete}
 |T(\gamma,\lambda)|\ll_\e(\N\frq)^{-1/k+\e}.
\end{equation}
Expansion of $\rho$ in additive characters reduces us to $\rho=1$.
The average is zero unless the resulting linear character is trivial
on $\frq$, by translation. Factor the remaining average by the
Chinese remainder theorem.

At a prime ideal of residue size $q$ with exponent $m\ge1$ in
$\frq$ the phase has the form $\psi(x^k+b x)$ with $\psi$ an
additive character of exact conductor $m$ and $b$ integral.
This follows since every additive character at this level is a
multiple of $\psi$ by a ring element. At $m=1$ use Weil's bound
\cite{Weil} outside the finitely many residue characteristics
at most $k$, where the trivial estimate suffices with a fixed
constant. For $m\ge2$, split the units into classes modulo
$\pi^{m-l}$, $l=\lfloor m/2\rfloor$. Summation over the lifts
leaves only $kx^{k-1}+b\equiv0\bmod\pi^l$. There are
$O_{K,k}(1)$ unit classes modulo $\pi^l$ satisfying this.
Indeed, divide by the fixed power of $\pi$ in $k$ when possible,
losing at most $q^{v(k)}$ lifts, and use the bounded kernel of the
$(k-1)$st power map on units modulo any $\pi^j$. Away from primes
dividing $k-1$ this kernel has size at most $k-1$ by Hensel's
lemma. At the remaining primes apply the logarithm on a fixed
sufficiently deep unit group. The normalized unit contribution
is thus $O_{K,k}(q^{-l})$.

The multiples of $\pi$ contribute at most $q^{-1}$ for $m\le k$.
For $m>k$, writing $x=\pi z$ and summing the lifts of $z$ modulo
$\pi^{m-k}$ gives zero unless $\pi^{k-1}\mid b$, and otherwise
$q^{-1}$ times a normalized sum of the same type at level $m-k$.
Because $\lfloor m/2\rfloor\ge m/k$ for $m\ge2$, induction gives
$O_{K,k}((m+1)q^{-m/k})$. Multiplying over prime powers proves
\eqref{complete}, by the divisor bound for ideals.
There are at most $\N\frq$ classes with conductor $\frq$.
Since $\den\gamma\le\N\frq$, the convergence of the Dedekind zeta function to the right of one
therefore gives the series assertion in \eqref{summable} for small $\delta>0$ whenever $s>2k$.

Put
\[
 J(b,c)=\int_V w(z)\E(bz^k+cz)\,dz,\qquad
 H_v(b)=1+|b_v|,\qquad H(b)=\prod_{v\mid\infty}H_v(b)^{d_v}.
\]
For every $A>0$,
\begin{equation}\label{osc}
 |J(b,c)|\ll_A H(b)^{-1/2}
 \prod_{v\mid\infty}(1+|c_v|/H_v(b))^{-A}.
\end{equation}
In each factor with large $|b_v|$ and bounded ratio
$|c_v|/H_v(b)$ this is stationary phase in dimension $d_v$.
After division by $|b_v|$ the Hessian is uniformly nonsingular
on the support. At a complex place this follows from the nonzero
second complex derivative of the holomorphic monomial, on taking
the real part. The normalized phases form a compact family, so
the estimate is uniform by a finite partition of unity. For large
ratio use repeated integration by parts, and for bounded parameters
the trivial bound suffices. This proves \eqref{osc} and in
particular the integral assertion in \eqref{summable} for small
$\delta>0$.

Poisson summation in the residue classes of $\fri\frq$ gives
\begin{equation}\label{poisson}
 X^{-1} f(\gamma+\beta)=
 \sum_{\lambda\in(\fri\frq)^{-1}\frd^{-1}}
 T(\gamma,\lambda) J(P^k\beta,-P\lambda).
\end{equation}
The term $\lambda=0$ is $T(\gamma)I(P^k\beta)$.
Every nonzero element in the dual lattice has absolute norm at
least $c_K/(\N\fri\N\frq)$. Consequently, if $b=P^k\beta$, the
points with coordinates $P\lambda_v/H_v(b)$ have mutual distances
in the maximum norm at least
\begin{equation}\label{gap}
 c_{K,\fri}\left(\frac{X}{\N\frq\,H(b)}\right)^{1/D_0}.
\end{equation}
On the small major arcs, $\N\frq\le(\den\gamma)^{D_0}\le Q^{D_0}$
and $H(b)\ll Q^{D_0}$. By \eqref{osc} and packing in concentric
shells, the sum over $\lambda\ne0$ is $O_A(P^{-A})$ for every
$A$. This proves \eqref{mapprox}.

\subsection{When separation fails}
If $\theta\notin\mathcal L$, choose $y$ as in the failure of
\eqref{separate}. For a suitable $\alpha\in\frd^{-1}$ we have
$\|k\theta y-\alpha\|\le P^{1-k}$. Set
$\gamma=\alpha/(ky)$ and $\beta=\theta-\gamma$ in chosen lifts.
Then $(ky)\subseteq\frq$ and
\[
 \N\frq\ll|N_{K/\Q}y|,\qquad
 1+P^k|\beta_v|\ll P/|y_v|\quad(v\mid\infty).
\]
Hence $\N\frq\,H(P^k\beta)\ll X$. This product bound is why
no balance assumption on the embeddings of the denominator is
needed. By \eqref{gap} the rescaled lattice has separation bounded
below by a positive constant. Summing \eqref{osc} in \eqref{poisson}
and using \eqref{complete} gives
\begin{equation}\label{envelope}
 X^{-1}|f(\theta)|\ll_\e
 (\N\frq)^{-1/k+\e}\, H(P^k\beta)^{-1/2}.
\end{equation}
The $s$th power of this bound is summable over $\gamma\in\HH$
and integrable in $b=P^k\beta\in V$, for small $\e$.
For an upper bound we may sum over all possible approximants.
More explicitly, for each $\gamma$ unfold all translates of a
lift by $\frd^{-1}$, bounding the integral by that on $V$.
Changing variables contributes $X^{-k}$. Outside
$\mM_k(Q;P)$ every pair used has either $\den\gamma>Q$ or
$\|b\|>Q$, so that the tail saves a factor $Q^{-\delta}$
for some $\delta>0$. Indeed the majorant is still summable after
multiplication of its $s$th power by
$(\N\frq)^\delta H(b)^\delta$ since $s>2k$. Taking $\delta$
smaller if necessary, \eqref{interpolated} gives the same saving
for $Q\le P^{1/4}$. This proves Proposition~\ref{scalar}.

\subsection{The sharper rational threshold}
For $\Q$ only, put
\begin{equation}\label{ak}
 h(k)=
 \begin{cases}
 k^2 & (3\le k<20),\\
 \lceil k(\log k+4.20032)\rceil & (k\ge20),
 \end{cases}
 \qquad
 s(k)=\max\{h(k),\lceil L(k)\rceil\}.
\end{equation}
Then $2k+3\le h(k)\le s(k)\le k^2$ and
$s(k)\le(1+o(1))k\log_2 k$ by Proposition~\ref{local}.

When $k\ge20$ is odd and no congruences are prescribed, replace
$f$ by the sum over $0$ and all signed integers of absolute value
at most $P$ with prime factors at most $P^\eta$, with unit weights.
Take $P$ integral, $\eta>0$ fixed sufficiently small, $\rho=1$
and $w=\ind_{[-1,1]}$ in $T$ and $I$. For $s\ge h(k)$, $Q=(\log P)^\tau$ and
$0<\tau<1/15$, \eqref{full} and \eqref{summable} still hold with some $\delta>0$,
and on $\mM_k(Q;P)$ one has
\begin{equation}\label{smooth}
 P^{-1}f(\gamma+\beta)=
 c_k T(\gamma)I(P^k\beta)+O((\log P)^{-1/4})
\end{equation}
for some $c_k>0$.

Here are the precise inputs from Br\"udern and Wooley \cite{BW}.
Their (7.8) and the choice $D=9.027901$ in the proof of their
Theorem 1.1 yield $G_0(k)\le k(\log k+4.2003199)<s$.
By the argument before their (6.14), $s$ admits a negative
minor arc exponent. Theorem 6.1 there bounds the integral of
the $s$th power of the absolute value of the positive smooth sum
by $O(P^{s-k}Q^{-\nu})$ for some $\nu>0$ on the complement of
the arcs $q\le Q$, $|q\theta-a|\le Q P^{-k}$. That complement
contains our minor arcs. Their approximation between (6.14) and
(6.15) applies on the stated major arcs. By sum-integral comparison,
\[
 \frac1k\sum_{1\le m\le P^k}m^{1/k-1}\ex(\beta m)
 =\int_0^P\ex(\beta u^k)\,du+O_k(1+|\beta|P).
\]
Since $k$ is odd, $T(\gamma)$ is real by $x\mapsto-x$. Add zero and the conjugate sum to obtain \eqref{smooth} and the
minor arc bound. Now $I(\beta)\ll (1+|\beta|)^{-1/k}$ by
substitution and integration by parts. This and \eqref{complete}
prove \eqref{summable}. Integrating \eqref{smooth} on the major
arcs of total measure $O(Q^3 P^{-k})$ proves the remaining
assertion of \eqref{full}.

\section{Global solutions}\label{sec:integral}

For the number field assertion of Theorem~\ref{C}, choose rationals
$s_j>\threshold(k_j)$ sufficiently close to $\threshold(k_j)$
that $\sum_j1/s_j>r$. For Theorem~\ref{weak} make this choice
preserving \eqref{weakcondition} with $s_j$ in the denominators.
This is possible by the finiteness observation in
Section~\ref{sec:packing}. For the sharper existence assertion over $\Q$, use $s_j=s(k_j)$
from \eqref{ak} on columns for which $s(k_j)<\threshold(k_j)$
and use the ordinary choice on the rest. In the existence problem
a zero column gives an immediate solution. Otherwise
Lemma~\ref{selection} reduces matters to \eqref{strict}. We retain
$r,n,A$ for the system in hand and take the coefficients integral.
For each ordinary column we have $s_j>\threshold(k_j)\ge
k_j\mu(k_j)$. On a column using \eqref{ak} we have
$s_j\ge L(k_j)$. The local measures of Theorem~\ref{alllocal}
and Proposition~\ref{local} may be used side by side in
Lemma~\ref{measure}. This verifies the hypothesis of
Lemma~\ref{nonsing} even for a mixture of the two choices.

For each $j$ take the weight $w_j^\infty$ and congruence
indicator $\rho_j$ of Proposition~\ref{scalar}, using one common
modulus $\fri$. For existence take $\fri=\OO$, and use a signed
smooth sum precisely when $s_j=s(k_j)<\threshold(k_j)$ in
the rational refinement. This requires $k_j\ge20$.
For the latter columns $w_j^\infty$ in the real integral means
$\ind_{[-1,1]}$. The superscript distinguishes these weights from
the column weights $1/s_j$. Use subscripts $j$ on $f,T,I$ for
these choices, and put $c_j=1$ except in \eqref{smooth}, where
$c_j=c_{k_j}$.

Let $Y$ tend to infinity through $M$th powers of positive integers,
$M=\operatorname{lcm}_j k_j$, and set
\[
 P_j=Y^{1/k_j},\quad X_j=P_j^{D_0},\quad
 \Lambda=\sum_{j=1}^n1/k_j,\qquad g_j=X_j^{-1}f_j .
\]
By orthogonality the weighted number of zeros is
\[
 Y^{D_0\Lambda}\int_{\T^r}
       \prod_{j=1}^n g_j(\ba_j\cdot\bal)\,d\bal .
\]

\begin{proposition}\label{asym}
Suppose \eqref{strict} holds with $\ge$ in place of $>$. For the
ordinary sums assume $s_j>\threshold(k_j)$, and for any signed
smooth sums assume the hypotheses following \eqref{ak}. The count
above is
\begin{equation}\label{count}
 Y^{D_0(\Lambda-r)}
 \left(\cS\cJ\prod_{j=1}^n c_j+o(1)\right)
\end{equation}
where $\cS$ and $\cJ$ are given in \eqref{series}
and \eqref{integral}. If all sums are ordinary, the error inside
the parentheses is $O(Y^{-\eta})$ for some $\eta>0$. The main
coefficient is positive if the archimedean weights are positive
in a neighbourhood of a zero of full rank at each infinite place
and the prescribed classes admit integral zeros of full rank at
all finite places.
\end{proposition}

All estimates here are for fixed data, including the matrix and
the local conditions. The variable thresholds are independent of
the matrix.

\subsection{Minor arcs}
For ordinary sums put $Q=Y^\tau$ with
$0<\tau<1/(10\max_j k_j)$. If signed smooth sums occur, take
$Q=(\log Y)^\tau$ with $0<\tau<1/(100(D_0r+1))$.
Our simultaneous major arcs are the boxes about $\bu\in\HH^r$
of additive order $q\le Q$, defined by
$\|\bal-\bu\|\le Q/Y$ with suitable lifts, using the maximum
norm over the coordinates. These boxes are disjoint for large
$Y$, since their distinct centres are at least $\gg Q^{-2}$
apart. Write $\mm$ for the complement and take
$Q'=Q^{1/(2r)}$.

For any column basis $B$, each $\bal\in\mm$ has some $j\in B$
with $\ba_j\cdot\bal\in\mm_{k_j}(Q';P_j)$.
Indeed, otherwise $A_B^t\bal$ lies within $Q'/Y$ of a torsion
vector of order at most $(Q')^r$ by multiplication of the
denominators. Inverting $A_B^t$ on chosen lifts gives a point
within $O_B(Q'/Y)$ of $\bal$ whose order is at most
$O_B((Q')^r)$, since an integer multiple of $(A_B^t)^{-1}$ has
entries in $\OO$. This contradicts $\bal\in\mm$.

The map $\bal\mapsto A_B^t\bal$ of $\T^r$ onto itself preserves
normalized Haar measure. It follows from \eqref{full} that
\[
 \int_{\mm}\prod_{j\in B}|g_j(\ba_j\cdot\bal)|^{s_j}\,d\bal
 \ll Y^{-D_0r}Q^{-\eta},
\]
for some $\eta>0$, by taking one factor on its minor arcs and the others on their
whole tori. Fixed constants in the logarithmic cutoffs are
harmless by decreasing the exponent for the scalar minor arc
bound. Apply \eqref{holder} with $u_j=|g_j|/C$, where $C$ is
a fixed upper bound for all $|g_j|$, and then H\"older's
inequality over the $D$ bases. The simultaneous minor arcs
contribute $O(Y^{-D_0r}Q^{-\eta})$ to the normalized count.

\subsection{Major arcs}
For $\bal=\bu+\bbe$ in a box, \eqref{mapprox} or \eqref{smooth}
gives
\[
 g_j(\ba_j\cdot\bal)=c_j T_j(\ba_j\cdot\bu)
 I_j(Y\ba_j\cdot\bbe)+O(\mathcal E),
\]
where $\mathcal E=Y^{-A}$ for any fixed $A$ in the ordinary case,
and $\mathcal E=(\log Y)^{-1/4}$ in the presence of smooth sums.
We may increase the scalar cutoff slightly to absorb fixed
coefficients. The boxes have total measure
$O(Y^{-D_0r}Q^{2D_0r+1})$ by counting the points killed by each
integer $q\le Q$. Thus the integrated error is
$O(Y^{-D_0r}Q^{-\eta})$ for some $\eta>0$.
Define
\begin{align}
 \cS&=\sum_{\bu\in\HH^r}
              \prod_j T_j(\ba_j\cdot\bu),\label{series}\\
 \cJ&=\int_{V^r}\prod_j I_j(\ba_j\cdot\bbe)\,d\bbe.
 \label{integral}
\end{align}
Both converge absolutely. For the integral apply \eqref{holder}
to the absolute integrands divided by a fixed upper bound, use
H\"older, and change variables by $A_B^t$ on each basis, using
\eqref{summable}. For the series use $|T_j|\le1$ and the same
argument on the countable group. The map $A_B^t$ on $\HH^r$
is onto with finite kernel since it is invertible on $K^r$ and
maps the lattice $(\frd^{-1})^r$ into itself with finite index.

After changing variables to $Y\bbe$ in each box, the major arc
main term involves the truncations $q\le Q$ and
$\|Y\bbe\|\le Q$. In either omitted tail every basis
has a column whose argument has order $\gg Q^{1/r}$ or norm
$\gg Q$, respectively, by the same inversion as for the minor
arcs. Applying \eqref{holder} on the tail and using the extra
powers in \eqref{summable} saves $Q^{-\eta}$, after decreasing
$\eta$ if necessary. This proves \eqref{count}.

\subsection{Local densities}
The integral \eqref{integral} is the value at zero of the
continuous density of the image of
$\prod_j w_j^\infty(x_j)\,d\bx$ under $\boldsymbol F$, by Fourier
inversion and absolute convergence. Suppose the weights are positive near
the prescribed full rank points. Using the components of $\boldsymbol F$ and the remaining
coordinates as local coordinates at each place gives a positive
lower bound on the density near zero. Thus $\cJ>0$.

The series \eqref{series} is a product over the finite places.
For a prime ideal $\mathfrak p$ put $q=\N\mathfrak p$, and use
the local conditions in $\rho_j$ at $\mathfrak p$. The factor is
\begin{equation}\label{lf}
 \sigma_{\mathfrak p}=\lim_{m\to\infty}
 q^{-m(n-r)}
 \#\{\bx\bmod\mathfrak p^m:
 \boldsymbol F(\bx)\equiv0\bmod\mathfrak p^m,\
 \bx\text{ satisfies the local conditions}\}.
\end{equation}
Indeed, for an ideal $\mathfrak a$ divisible by $\fri$, the sum
restricted to vectors killed by $\mathfrak a$ equals the analogous
normalized count modulo $\mathfrak a$ by orthogonality on
$\OO/\mathfrak a$. It factors by the Chinese remainder theorem.
Taking increasing finite sets of prime ideals including those
dividing $\fri$ and then increasing the exponents gives the result
by absolute convergence. The individual limits exist by the same
argument applied to one prime at a time, using only its own
congruence conditions. At primes away from $\fri$, the sum of
absolute values of the nonconstant terms is summable over the
primes. For example apply the absolute convergence proof with
every $\rho_j=1$ and retain only nonzero terms supported on
one prime. Hence $\sum_{\mathfrak p}|\sigma_{\mathfrak p}-1|<\infty$.

Suppose the local conditions admit an integral zero of rank $r$
at each finite place. On a sufficiently small
neighbourhood of such a zero the local change of coordinates used
above is analytic with constant nonzero absolute Jacobian. Its image
contains a product of balls. Restricting the first $r$ coordinates
to $\mathfrak p^m$ and the others to fixed balls shows that the
measure before imposing the congruence on $\boldsymbol F$ is
reduced to at least $c_{\mathfrak p} q^{-mr}$ for all large $m$,
with $c_{\mathfrak p}>0$. Here the neighbourhood is taken inside
the prescribed local classes and the local unit ball has measure
one. Thus every factor in \eqref{lf} is positive, including at
primes where the Jacobian minor is divisible by $\mathfrak p$.
This gives $\cS>0$.

\subsection{Approximation and conclusion}
We now return to the strict inequalities. At unrestricted finite
places, Lemma~\ref{nonsing} and weighted scaling give integral
zeros of full rank. For Theorem~\ref{weak} first perturb the given local zeros to
zeros of rank $r$ with all coordinates nonzero, as described
in the proof of Lemma~\ref{nonsing}. Include all infinite places, filling in
unspecified ones arbitrarily in this way. A common weighted
scaling by a positive rational integer makes the specified finite
zeros integral. Apply the same scaling to the targets at infinity
and shrink all neighbourhoods as needed. Use weights positive near the scaled targets and
supported in the specified archimedean neighbourhoods, and at the finite
places use sufficiently small residue classes, combined by the
Chinese remainder theorem. Take $Y=H^M$ with $H$ a positive
rational integer tending to infinity and $H\equiv1\bmod\fri$.
Equation \eqref{count} gives an integral zero $\bx$.
The point with coordinates $x_j/H^{M/k_j}$ lies in the desired
archimedean neighbourhoods and retains the specified finite
residues. Undo the initial scaling. All coordinates are nonzero
because the archimedean supports avoid the coordinate hyperplanes.

For existence alone take all $\rho_j=1$ and choose archimedean
zeros of rank $r$ without zero coordinates, scaled into the open
unit boxes. Choose ordinary weights positive near the corresponding
coordinates. Since $\Lambda>r$, Proposition~\ref{asym} gives
nontrivial zeros even if the origin has positive weight. This proves
Theorem~\ref{C}, using the smooth sums only for the sharper rational
threshold. Equal exponents give Theorem~\ref{A}. The bounds
\eqref{ak} and \eqref{bound}, together with \eqref{lower},
give Theorem~\ref{B}.

\begin{remark}
In the strict criterion $\sum_j k_j^{-2}>r$ one may include
$k_j=1$. If the linear columns are dependent, use them alone.
Otherwise project away their span, apply Theorem~\ref{C} in
the quotient, and solve for the linear coordinates. If the
quotient is zero any choice of a nonzero remaining coordinate
will do. The endpoint fails for an invertible linear system.
\end{remark}

\section{Uniformity when the field varies}\label{sec:uniform}

We give two further bounds in a common odd degree.
Here the field is allowed to depend on $k$.

\begin{theorem}\label{universal}
As $k\to\infty$ through odd integers,
\[
 D_E(k,r)\le(1/6+o(1))rk^2
\]
uniformly over all number fields and nonarchimedean local fields $E$
and all $r$. If $k$ is also cube-free, then uniformly over the
same fields and all $r$,
\[
 D_E(k,r)\le (4k\log k+O(k))r .
\]
For each fixed number field this second bound holds for all
sufficiently large odd $k$, with an absolute implied constant.
\end{theorem}

By the square-free assertion of Theorem~\ref{B}, the order of
the uniform bound for cube-free $k$ is best possible.

Can we remove the cube-free hypothesis? More precisely, does
$\sup_E D_E(k,r)\ll rk\log k$ hold for all odd $k\ge3$ and all $r$,
with $E$ ranging over the same fields and the implied constant absolute?

\subsection{The local estimate}
Fix $1/6<\alpha<1$ and repeat Section~\ref{sec:wild}
with $t=q^{-1/(\alpha k)}$. We show that the total negative
contribution, relative to $t^N$, tends to zero uniformly.
For the possible depth-one shell, \eqref{depthone} gives
\[
 A_i\ll (q^{1/(\alpha k)}-1)\min(1,kq^{-1/2}).
\]
The same bound applies to the only possible negative step in the
tame proof, by \eqref{gauss}. This is $O_\alpha((\log k)/k)$,
by separating $q\le k^2$ and $q>k^2$ and using
$e^z-1\le ze^z$ for $z\ge0$.

For a deeper shell with $C_i<B_i$, use \eqref{deep} and
$du(v-1)\le k$ to get $|V_i|\ll\min(1,k q^{-h})$. By \eqref{length},
$N-i-1\le h\max(2,1+u/(p-1))/d\le h(1+k/6)$ for $k\ge7$. Writing $Z=q^h$ and using
$u\le k/(pd)$, we get
\[
 A_i\ll_\alpha\frac{\log Z}{k}
 Z^{2/(\alpha k)+1/(6\alpha)} \min(1,k/Z).
\]
For large $k$ the exponent on $Z$ is at most $1-\delta$ for some
$\delta=\delta(\alpha)>0$. Splitting at $Z=k$ bounds this by
$O_\alpha(k^{-\delta}\log k)$. By \eqref{slopes} at most $a$
indices have $C_i<B_i$, and $a\le\log_3 k$. This proves the claim,
and Lemma~\ref{measure} gives $D_E(k,r)\le\alpha rk^2$ for large $k$
uniformly over the local fields.

\paragraph{Cube-free degrees.}
Assume now that $k$ is cube-free. We claim that $t=q^{-1/M_0}$,
$M_0=4\log k$, suffices for all large $k$. For tame powers this
follows from the estimate $2\log_2 k<M_0$ in the proof of
Proposition~\ref{local}. In the wild case $a\le2$, so at most
two deep shells can contribute. For each such shell put $Z=q^h$
and $R=\max(2,1+u/(p-1))/d$ as in \eqref{cost}. Since $u\le p$,
\[
 R\le 5/(2d),\qquad
 A_i\le(q^{1/M_0}-1)Z^{R/M_0}\min(1,2k/Z)
\]
by \eqref{deep} and \eqref{length}. For fixed $\eta>0$ the bound
is $o(1)$ when $Z>k^{1+\eta}$. Otherwise it is at most
$(\exp((1+\eta)/4)-1)\exp((1+\eta)R/4)$.

Suppose, to the contrary, that positivity fails along a sequence
of fields, characters and cube-free degrees with $k\to\infty$.
Pass to subsequences on which the number of ties
is constant and $d$ stays bounded or tends to infinity. If all
deep costs tend to zero, the depth-one cost alone has limit superior
at most $\exp(1/2)-1<1$. Indeed use the trivial estimate for
$q\le k^{2+\eta}$ and \eqref{depthone} otherwise, then let
$\eta$ decrease to zero. In the remaining case pass to a subsequence
on which some deep cost stays bounded below. Then
$q\le k^{1+o(1)}$. With $c=\exp(1/4)-1$, the depth-one cost has
limit superior at most $c$.

If $d\to\infty$, then $R\to0$ for each tie. The total limit
superior is at most $3c<1$. For bounded $d$ one has $p\to\infty$
and $R\le2+o(1)$. With only one tie the total is at most
$c(1+\exp(1/2))+o(1)$. With two ties the second has $B=2$,
so a subsequent depth-one shell has $k'=d$ and costs $o(1)$ by
\eqref{depthone}. The total is then at most
$2c\exp(1/2)+o(1)<1$. This rules out any sequence violating
positivity. Lemma~\ref{measure} yields the local bound
$4rk\log k$.

\paragraph{A fixed number field.}
For a fixed number field $K$ we also have
\begin{equation}\label{fixed}
 \sup_{v\text{ finite}} D_{K_v}(k,r)\le 2rk\log_2 k
\end{equation}
for all sufficiently large odd $k$. Indeed the tame calculation in
Proposition~\ref{local} works over any residue field, up to the
point where the prime-field sum estimate is used. For $p\mid k$
put $a=v_p(k)$ and let $e$ be the ramification index at $v$.
For large $k$ one has
$g=ea+\lfloor e/(p-1)\rfloor+1\le k$ since $e\le[K:\Q]$.
By logarithm and exponential on units of depth $g-ea$, every unit
congruent to $1$ modulo $\pi^g$ is a $k$th power. Use the uniform
lifts modulo $\pi^g$ of the $k$th powers of nonzero Teichm\"uller
representatives in Lemma~\ref{shelllemma}. At conductor at most $g$,
the restriction to the unramified subfield has modulus dividing
$p^{a+1}$, since $g\le e(a+1)$. The argument for \eqref{depthone}
therefore gives the bound with $k$ in place of $dp^{a-C_i}$.
Higher conductors give zero. Now apply the same calculation as
in \eqref{tb}, with $q$ in place of $p$, to prove \eqref{fixed}.

\subsection{A transfer using diminishing ranges}

The following argument separates the analytic cost of the transfer
from the number of equations. The diminishing ranges are classical
in Waring's problem \cite{Vaughan}. Here they are assigned to two
lists of bases. A different quotient of the column space can then
be used for each set of poorly approximated frequencies.

\begin{proposition}\label{transfer}
Let $k\ge3$ be odd. Put
\[
 u=2k+1,\qquad t=\lceil2k\log k\rceil,\qquad A_k=u+2t .
\]
Suppose $s\ge A_k$ is an integer and
$D_{K_v}(k,b)\le sb$ for all finite places $v$ of a number field
$K$ and all $1\le b\le r$. Then $D_K(k,r)\le sr$.
\end{proposition}

\begin{proof}
Give every column weight $1/s$. Lemmas~\ref{selection} and
\ref{pack} are purely linear and apply unchanged. We may therefore
assume \eqref{strict}, decreasing $r$ if necessary, and work with
$s$ disjoint bases. The proof of Lemma~\ref{nonsing} applies with
our local hypothesis at every stage of the induction. As before
we take integral coefficients.

Reserve $u$ bases, and choose two further disjoint lists of $t$
bases each. For each of the lists use scales
\[
 P_i=P^{\lambda_i},\qquad
 \lambda_i=\left(1-\frac1{10k^2}\right)(1-1/k)^{i-1}
 \quad(1\le i\le t)
\]
for its successive bases. Use scale $P$ elsewhere, in particular
on the $u$ reserved bases. Write $X=P^{D_0}$ and $Y=P^k$.
Normalize the sums $g_j$ by the $D_0$th power of their actual
scales, and use smooth nonnegative product weights without finite
congruence conditions. On the full-scale columns take weights
positive around archimedean solutions with no coordinate zero.
Such points exist since these columns contain two disjoint bases.
For each of the lists take nonzero weights supported within
distance $\eta$ of $1$ at every infinite place, where $\eta>0$
is a sufficiently small fixed constant.

Use the simultaneous arcs of Section~\ref{sec:integral} with
$Q=(\log Y)^{1/(100(D_0r+1))}$ and $Q'=Q^{1/(2r)}$.
The integrated major term for this normalized product is
\begin{equation}\label{dimin}
 X^{-kr}\left(\cS\cJ_*\prod_{j\text{ in the lists}} I_j(0)+o(1)\right),
\end{equation}
where $\cS$ uses all columns and $\cJ_*$ uses the full-scale
columns only. Indeed the proof of \eqref{mapprox} still applies
on these arcs since every scale is a fixed positive power of $P$.
In each of the lists the argument of $I_j$ is
$O(Q(P_i/P)^k)$, which tends to zero by a power of $P$.
The convergence argument of Section~\ref{sec:integral} uses only
$u$ bases here. The bounds \eqref{complete} with $\lambda=0$
and \eqref{osc} give \eqref{summable} already for $u>2k$.
Thus \eqref{dimin} follows, with positive leading constant by
the same density arguments.

Fix a reserved basis $B$, and use coordinates
$\theta_j=\ba_j\cdot\bal$ for $j\in B$. Fix any $r-b$ of
these, and let $d\nu$ be probability Haar measure on the resulting
coset in $\T^r$. For the product $U$ of the normalized sums of
either list, we claim
\begin{equation}\label{fibre}
 \int |U|^2\,d\nu\ll X^{-b\sum_{i=1}^t\lambda_i}.
\end{equation}
Let $W$ be the span of the fixed columns. From each of the $t$
bases choose $b$ columns projecting to a basis modulo $W$,
bounding all discarded factors by constants. Write $C_i$ for the
matrix of the chosen columns in fixed quotient coordinates.
On expanding the remaining square, orthogonality requires
\[
 \sum_{i=1}^t C_i(\bx_i^{[k]}-\by_i^{[k]})=0
\]
with powers taken coordinatewise. Indeed the annihilator of the
kernel of the coordinate map is the image of the dual map, which
lies in $W$. Equivalently, one may integrate first on its identity
component.

Suppose $i$ is the first index with $\bx_i\ne\by_i$. For a
differing coordinate the nonzero integral difference has absolute
value at least one in some archimedean embedding, by its norm.
On the support at that place
$|x^k-y^k|\gg_k P_i^{k-1}|x-y|$, by factoring the difference.
But after multiplication by $C_i^{-1}$ the later terms contribute
$O(\eta P_{i+1}^k)=O(\eta P_i^{k-1})$, or zero if $i=t$.
Choose $\eta$ small enough for the finitely many possible matrices
and embeddings. This contradiction leaves only diagonal pairs.
At level $i$ there are $O(X^{b\lambda_i})$ such pairs before
normalization, proving \eqref{fibre}.

Let $\mathcal L_*$ be defined by \eqref{separate} with
$2P^{1-k}$ on the right. For each full-scale normalized sum $g$,
\begin{align}
 \sup_{\theta\in\mathcal L_*}|g(\theta)|
     &\ll_\e X^{-1/(k(k+1))+\e},\label{strongsep}\\
 \int_{\T\setminus\mathcal L_*}|g|^u&\ll X^{-k},\qquad
 \int_{\mm_k(Q';P)\setminus\mathcal L_*}|g|^u=o(X^{-k}).
 \label{weaksep}
\end{align}
In fact a ball of radius $P^{-k}/(4k)$ about a point of
$\mathcal L_*$ lies in $\mathcal L$. Reproduce $g$ with the
kernel used for \eqref{sampling} at bandwidth $P^{k+\rho}$ for
any fixed $\rho>0$. The part outside this ball is negligible
to every power of $P$. Applying H\"older's inequality to the
absolute kernel, of bounded $L^1$ norm, gives on $\mathcal L_*$
\[
 |g|^{k(k+1)}\ll X^{k+\rho}
 \int_{\mathcal L}|g|^{k(k+1)}+O(P^{-100D_0}).
\]
Now \eqref{sepmoment} yields \eqref{strongsep} by taking $\rho$
small. For \eqref{weaksep} the proof of \eqref{envelope} works
with the factor two in the approximation error, and the same
summable tail applies since $u>2k$.

Write $U_1,U_2$ for the two list products. With $|U_1U_2|\,d\bal$
as measure, apply H\"older over the $u$ reserved bases, bounding
any extra factors trivially. It suffices to show that for every
reserved basis $B$,
\[
 \int_{\mm}|U_1U_2|\prod_{j\in B}|g_j(\theta_j)|^u\,d\bal
   =o(X^{-kr}).
\]
Separate the integral according to the subset of coordinates
$\theta_j$ in $\mathcal L_*$, of cardinality $b$. If $b=0$,
bound both lists by constants. At least one coordinate lies in
$\mm_k(Q';P)$, so \eqref{weaksep} and the Haar change of variables
give the result. For $b\ge1$, fix the $r-b$ remaining coordinates.
Use \eqref{strongsep} on the $b$ factors and Cauchy--Schwarz
with \eqref{fibre} on the two lists. Integrate in the fixed
coordinates by \eqref{weaksep}. The resulting bound is
\[
 \ll_\e X^{-k(r-b)-b\left(u/(k(k+1))+\sum_i\lambda_i-u\e\right)} .
\]
This suffices, since
\[
 k-\sum_i\lambda_i
 \le\frac1{10k}+k(1-1/k)^t
 \le\frac{11}{10k}<\frac{2k+1}{k(k+1)} .
\]
This proves \eqref{dimin} for the whole integral. Once the
normalizations are removed, the main term grows without bound
since the $u$ reserved bases alone contribute $X^{ur}$.
\end{proof}

To finish the proof of Theorem~\ref{universal}, take
$s=\lceil\alpha k^2\rceil$ for any fixed $1/6<\alpha<1$ and
all sufficiently large $k$. For cube-free $k$ take $s=A_k$ by the preceding local estimate.
For fixed $K$, use $s=A_k$
and \eqref{fixed}, noting that $4>2/\log 2$.

\section{The leading constant over a fixed field}\label{sec:sharp}

We first prove the local analogue of Theorem~\ref{B} over every
fixed number field, and give matching global obstructions. For the
global upper bound we state separately the consequence of a recent
analytic estimate of Davidson and Wooley. None of the preceding
theorems requires that estimate.

\begin{theorem}\label{Klocal}
Let $K$ be a fixed number field and let $r=r(k)\ge1$ be arbitrary.
Then
\[
 \limsup_{\substack{k\to\infty\\k\ {\rm odd}}}
 \frac{\sup_{v\text{ finite}}D_{K_v}(k,r)}{rk\log_2 k}=1.
\]
The upper bound is uniform for fields of bounded degree, and
the lower bound is attained in the limit by systems with rational
integer coefficients which are anisotropic over $K$.
\end{theorem}

\subsection{Avoiding concentration in subfields}
Fix a degree bound $D$ and $0<\delta<1$. We use the same lifts
as in the proof of \eqref{fixed}, taking $g=1$ at tame places.
For $q\le k^{1+\delta}$, the choice $b=1$ in
Lemma~\ref{shelllemma} costs at most $(1+\delta)k\log_2 k$
per equation. For $q\ge k^3$ the bound $b\ll k/\sqrt q$ proved
there gives a cost $O(k)$. Consider the intermediate range
\[
 k^{1+\delta}<q=p^f<k^3,\qquad f\le D .
\]
Here $p$ tends to infinity. The ramification index $e$ need not
be one, but $p>e+1$ for large $k$. Thus $g=ea+1$ with
$a=v_p(k)\le D$, and conductors through $g$ restrict to the
unramified subfield with modulus dividing $p^{a+1}$.

Let $H$ be the subgroup of $k$th powers in $\F_q^\times$.
It has at least $(q-1)/k$ elements. As long as a proper subfield
of the current finite field meets the current subgroup in more
than the square root of the subgroup's size, replace the field and
the subgroup by that subfield and the intersection. At termination we
have a subgroup $H_0\subset\F_{p^{f_0}}^\times$ containing $-1$,
where
\[
 |H_0|\ge p^\beta,\qquad
 |H_0\cap L|\le |H_0|^{1/2}
 \quad(L\subsetneq\F_{p^{f_0}}\text{ a subfield})
\]
for some $\beta=\beta(D,\delta)>0$, since there are at most $D$
steps. Use in Lemma~\ref{shelllemma} the uniform lifts modulo
$\pi^g$ of the Teichm\"uller representatives of $H_0$.
These classes consist of powers, since $H_0\subset H$ and
$1+\pi^g\Ocal$ consists of powers.

To estimate their character means, restrict a character of conductor
at most $g$ to the unramified subfield of degree $f_0$. A trivial
restriction gives mean one. Otherwise we are averaging a primitive
additive character on the unramified ring $R$ of residue degree
$f_0$ and length $1\le j\le a+1$, that is, modulo $p^j$, over the
multiplicative lift of $H_0$. We verify the hypothesis of Tang and
Zhang \cite[Theorem 1.6]{TZ}, a form of the exponential sum estimate
for finite rings. The ring is a quotient by a prime ideal power
in a number field of degree $f_0$. Indeed lift an irreducible
monic polynomial of degree $f_0$ modulo $p$ to a monic integral
polynomial. Its root generates such a field, with unramified
completion of the required degree.

Write $\mu$ for uniform measure on the lift. For any subring
$R'\subseteq R$ and any $c,b\in R$ such that $bR'\ne R$, we have
\[
 \mu(c+bR')\le 2|H_0|^{-1/2}.
\]
In fact reduction is injective on the lift. The reduction of $bR'$
is either zero or a scalar multiple of a proper subfield. Surjective
reduction would force $bR'=R$ by iteration modulo successive powers
of $p$. On a scalar multiple of a proper subfield $L$ through zero
use the bound for $H_0\cap L$, after division by one point of the
intersection. On an affine translate $c'+b'L$ missing zero all
ratios of ordered pairs of distinct points are different. Indeed,
if two such ratios coincide, the common scalar carrying the first
pair to the second lies in $L^\times$ by subtraction. It must be
one since $c'\notin b'L$. Thus $m$ points in $H_0$ give
$m(m-1)\le |H_0|-1$.

As $|R|\le p^{D(D+1)}$, this verifies the required bound
$\mu(c+bR')<[R:bR']^{-\gamma}$ for some fixed $\gamma>0$ and
every proper $bR'$ when $p$ is large. All multiplicative convolution
powers of $\mu$ equal $\mu$. The cited theorem therefore bounds
every primitive character mean in modulus by $|R|^{-\tau}$ for
a fixed $\tau>0$. In particular $b=p^{-\tau}$ suffices in
Lemma~\ref{shelllemma}, at cost $O_{D,\delta}(k)$.
This proves the upper bound on letting $\delta$ decrease to zero.

\subsection{Cyclotomic coefficients}
Let $L$ be the normal closure of $K$, and let $a$ be maximal
with $\zeta_{2^a}\in L$. By Chebotarev's theorem there are
infinitely many rational primes $p$ splitting completely in $L$
with $v_2(p-1)=a$. Indeed in $L(\zeta_{2^{a+1}})$ take the
nonidentity automorphism over $L$. For such an odd prime put
$k=(p-1)/2^a$. In $\F_p$ the nonzero $k$th powers are the
reductions of the $2^a$th roots of unity, at a chosen prime over $p$.

Set $\zeta=\zeta_{2^a}$, $B=\Q(\zeta)$, $d=[B:\Q]$ and
$\varpi=1-\zeta$. The valuation at $\varpi$ assigns value $d$
to $2$. For $l\ge0$ use the coefficients
\[
 c_{dl+j}=2^l\varpi^j,\qquad 0\le j<d .
\]
Their valuations at $\varpi$ are their indices. Every nonempty
sum of distinct terms from $c_0,\ldots,c_{m-1}$ multiplied
individually by $2^a$th roots of unity is nonzero, by the term of
least valuation. At each embedding the modulus of this sum is
$O_B(2^{m/d})$ by geometric summation. Its absolute norm is
therefore at most $C_B 2^m$. Choose
$m=\lfloor\log_2 p\rfloor-O_B(1)$ so that this bound is less
than $p$. All such sums remain nonzero on reduction.

Replace the coefficients $2^b$ in \eqref{lower} by integral lifts
of the reductions of $c_b$ and take $r$ disjoint copies. The same
least-valuation argument proves anisotropy over $\Q_p$, hence
over $K_v$ at a place above $p$ and over $K$. Since
$m=\log_2 k+O_K(1)$, this proves Theorem~\ref{Klocal}.

\subsection{A consequence of the marked mean value estimate}

\begin{corollary}[Using {\cite[Theorem 12.6]{DW}}]\label{Kglobal}
For every fixed number field $K$ and arbitrary positive integers
$r=r(k)$,
\[
 \limsup_{\substack{k\to\infty\\k\ {\rm odd}}}
 \frac{D_K(k,r)}{rk\log_2 k}=1.
\]
Moreover, for every $\epsilon>0$ and all sufficiently large odd $k$
in terms of $K,\epsilon$, Theorem~\ref{weak} holds in common
degree $k$ with $\threshold(k)$ replaced by
$(1+\epsilon)k\log_2 k$.
\end{corollary}

\begin{proof}
The obstruction just constructed gives the lower bound. In the
other direction we use one even moment of a sum with nonnegative
weights. We reserve a basis of ordinary sums to handle the minor
arcs. In particular no estimate for the supremum of a marked sum
on minor arcs is needed.

Here is the precise input, with the normalization of
Section~\ref{sec:scalar}. We use (11.5), Theorem 12.6 and the
discussion of physical weights in \S12.9 of version 5 of \cite{DW}.
For sufficiently large $k$ there is an even $S$ with $S+1\le7k$
and a family of marked generators $d$ giving, for smooth nonnegative
$w$ supported in a sufficiently small fixed box about $1$ in $V$,
\[
 F_w(\theta)=\sum_d\sum_{z\in\OO}w(dz/P)\E(\theta(dz)^k),
 \qquad \int_\T |F_w|^S\ll X^{S-k}.
\]
The elements $d/|N_{K/\Q}d|^{1/D_0}$ lie in a fixed compact subset
of $V^\times$. For some $\kappa>0$ the quantities
$Z_d=X/|N_{K/\Q}d|$ and the norms of all prime divisors of $(d)$
are $\gg X^\kappa$. Also $c(X)=\sum_d|N_{K/\Q}d|^{-1}\asymp1$.
These are the only properties of the construction used here.
The moment estimate persists on inserting a fixed congruence
indicator $\rho(dz)$, by expanding the even moment and using
orthogonality and positivity. Write $F_{w,\rho}$ for this sum.
The trivial bound is $O(X)$ by lattice counting.

On $\mM_k(Q;P)$ with $Q=(\log P)^2$, for every $A>0$ we have
\[
 X^{-1}F_{w,\rho}(\gamma+\beta)
   =c(X)T(\gamma)I(P^k\beta)+O_A(X^{-A}).
\]
Indeed $d$ is a unit modulo $\fri\frq$ for large $X$, so
multiplication by $d$ permutes the complete sum, including the
residue class condition. Apply \eqref{poisson} in $z$ at scale
$Z_d^{1/D_0}$. The archimedean change of variable by
$d/|N_{K/\Q}d|^{1/D_0}$ has absolute determinant one. The
separation in \eqref{gap} is now $\gg Z_d^{1/D_0}/Q^2$ and the
smooth weights vary in a bounded family supported away from the
coordinate hyperplanes. The errors sum with weights $Z_d/X$.

Take $s=\lceil(1+\epsilon/2)k\log_2 k\rceil$. For sufficiently
large $k$ we have $s\ge S+1$ and the local hypothesis in
Lemma~\ref{nonsing} for weights $1/s$, by Theorem~\ref{Klocal}.
It suffices to consider systems satisfying \eqref{strict} for
these weights, by Lemma~\ref{selection} in the existence problem.
For approximation the stated condition already implies this one.
Choose local zeros of full rank without zero coordinates near the
targets, including all infinite places. By weak approximation in
$K$, choose $u_j\in K^\times$ near the $j$th coordinates at all
these places. Substituting $x_j=u_j y_j$ brings the target zeros
into the required boxes about $1$ at infinity and into integral
unit classes at the specified finite places. Clear denominators
in the equations. Use weights supported in the transformed target
neighbourhoods and positive near the new zeros. Combine the
required finite classes by the Chinese remainder theorem. At
unrestricted places scale full rank zeros to integral ones.

Pack $s$ disjoint bases by Lemma~\ref{pack}. Give one basis
ordinary weights and use $F_{w,\rho}$ elsewhere. For an ordinary
sum $g=f/X$ we have
\[
 \sup_{\mm_k(Q';P)}|g|=o(1)\quad
 \text{if } Q'\to\infty,\quad Q'\le(\log P)^2 .
\]
Indeed $g$ has Lipschitz constant $O(P^k)$. A value bounded away
from zero would give a ball of volume $\gg X^{-k}$ on which
$|g|$ is bounded below, outside the arcs of parameter $Q'/2$,
contrary to \eqref{full} applied at order $k(k+1)$, irrespective
of the size of $s$.

Use the simultaneous arcs of Section~\ref{sec:integral} with
$Y=P^k$, $Q=\log P$, $Q'=Q^{1/(2r)}$. On their complement some
ordinary factor is $o(1)$ after normalization. Apply H\"older
to $S$ further bases, bounding excess factors trivially. The
even moment above and Haar invariance give $o(X^{-kr})$ for the
normalized minor arc integral. On the major arcs the preceding
Poisson formula proves \eqref{count} with one factor $c(X)$
per marked column. Absolute convergence uses $s>2k$. The main
coefficient stays bounded below by a positive constant for each
fixed system. Taking $P$ integral and congruent to one modulo
$\fri$ as before gives the approximating point $(u_j y_j/P)_j$
from the integral zero $\by$ counted in the new coordinates. Letting $\epsilon$ tend to
zero proves the upper bound.
\end{proof}

\appendix
\section{A bound in terms of multiplicative covers}

There is a related argument over arbitrary fields. A finite cover of the
multiplicative group replaces the filtration by local units. The idea of using one multiplier from each power class goes back,
in the finite-field case, to Naslund's bound for the Lov\'asz number
of generalized Paley graphs \cite[Theorem~5 and Lemma~6]{Naslund}.

\begin{theorem}
Let $F$ be a field and $S_j=-S_j\subset F^\times$ for $1\le j\le s$.
Suppose that there are $d_j$ nonzero multipliers $u_{j\ell}$ such that
for every $x\in F^\times$ some $u_{j\ell}x$ belongs to $S_j$.
If
\[
              \sum_{j=1}^s\frac1{d_j}>r,
\]
then every $r$ by $s$ matrix $A$ over $F$ has a nonzero null vector
with $j$th coordinate in $S_j\cup\{0\}$.
\end{theorem}

In particular, if $-1$ is a $k$th power and
$d=[F^\times:F^{\times k}]$ is finite, any $r$ diagonal forms of
degree $k$ in more than $rd$ variables have a common nontrivial
zero over $F$. For example, when $F=\Q_p$ and $k$ is odd, the standard
decomposition of $F^\times$ gives
$d=k\gcd(k,p-1)p^{v_p(k)}\le k^2$. This recovers the square bound
over $\Q_p$ without exponential sums.

The bound in terms of $d$ is attained in general.
For $F=\mathbb C((t))$ the index is $k$ by the valuation and extraction
of roots of units. Each of $r$ disjoint copies of
$\sum_{i=0}^{k-1}t^i x_i^k$ has only the trivial zero, since its
nonzero terms have distinct valuations.

\begin{proof}
We recall the finite group estimate. Given a finite abelian group
$G$ and $D=-D\subset G\setminus\{0\}$, let $M(D)$ be the minimum
of $f(0)$ over the functions
\[
 f(x)=1+\sum_{\chi\ne 1}a_\chi\,\Re\chi(x),\qquad a_\chi\ge0,
       \qquad f|_D=0 ,
\]
where the sum is over nonprincipal characters. The feasible set is
nonempty by character orthogonality. If $C\subset G^m$ has the
property that every difference of two distinct elements has some
coordinate in the corresponding $D_i$, then
\[
                |C|\le\prod_{i=1}^m M(D_i).
\]
In fact, summing $\prod_i f_i(x_i-y_i)$ over $x,y\in C$ gives
$|C|\prod_i f_i(0)$ and is at least $|C|^2$ by the nonnegative
Fourier coefficients.

Write $D^c=G\setminus(\{0\}\cup D)$. We use
$M(D^c)\le |G|/M(D)$, the abelian case of the complement identity
for vertex-transitive graphs \cite[Theorem~8]{Lovasz}. For a direct proof,
linear programming duality gives real $b_x$ for $x\in D$ with
\[
  1+\sum_{x\in D} b_x=M(D),\qquad
  1+\sum_{x\in D} b_x\Re\chi(x)\ge0\quad(\chi\ne1).
\]
The function
$\mathbf1_{\{0\}}+\tfrac12\sum_{x\in D}b_x
(\mathbf1_{\{x\}}+\mathbf1_{\{-x\}})$
is even with nonnegative Fourier coefficients and mean $M(D)/|G|$.
After division by its mean it is admissible for $D^c$, as required.

Let $\Lambda_N$ be the additive group generated by all monomials of
degree at most $N$ in the entries of $A$ and the multipliers,
including the constant $1$. Its rank $e_N$ over $\mathbb Z$ in
characteristic zero, or dimension over the prime field in positive
characteristic, grows at most polynomially in $N$. Thus
$e_{N+1}/e_{N-1}$ approaches one along a subsequence. Otherwise
the ranks would grow at least geometrically in steps of two.

In positive characteristic take $G=\Lambda_N$ and $D_j=G\cap S_j$.
For each $j$ the set of tuples
\[
  (u_{j1}x,\ldots,u_{jd_j}x),\qquad x\in\Lambda_{N-1},
\]
satisfies the difference condition with $D_j$ in every coordinate.
Consequently $M(D_j)\ge|\Lambda_{N-1}|^{1/d_j}$.
Some fibre of $A$ on $G^s$ has at least
$|G|^s/|\Lambda_{N+1}|^r$ elements. If the asserted vector does not
exist then this fibre satisfies the difference condition with
$D_j^c$ in coordinate $j$. Hence
\[
  \frac{|G|^s}{|\Lambda_{N+1}|^r}
       \le \prod_j M(D_j^c)
       \le |G|^s|\Lambda_{N-1}|^{-\sum_j1/d_j}.
\]
Taking logarithms gives $e_{N-1}\sum_j1/d_j\le r e_{N+1}$, a
contradiction along the chosen subsequence.

In characteristic zero each $\Lambda_N$ is free abelian. Choose a
basis for each and write $B_N(T)$ for the box of elements with
coordinates of absolute value at most $T$. For fixed $N$, each
multiplier sends $B_{N-1}(T/C_N)$ into $B_N(T)$ and $A$ sends
$B_N(T)^s$ into $B_{N+1}(C_N T)^r$, for some fixed $C_N>0$.
For a positive integer $T$ take
\[
 G=\Lambda_N/(4T+1)\Lambda_N,\qquad
 D_j=\text{image of }S_j\cap B_N(2T)\text{ in }G .
\]
Reduction is injective on $B_N(2T)$, so it preserves the difference
tests on $B_N(T)$. The same argument gives
\[
 \frac{|B_N(T)|^s}{|B_{N+1}(C_N T)|^r}
    \le |G|^s |B_{N-1}(T/C_N)|^{-\sum_j1/d_j}.
\]
Comparing powers of $T$ as $T\to\infty$ again gives
$e_{N-1}\sum_j1/d_j\le r e_{N+1}$, completing the proof.
\end{proof}

\end{document}